\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype,booktabs}
\ifdefined\pdfglyphtounicode\pdfglyphtounicode{Eth}{0110}\fi
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en},unicode=true,pdfauthor={Santiago Pineda Montoya; Vedran Menđušić}]{hyperref}
\newtheorem{introtheorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[lemma]{Example}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathbb F}

\newcommand{\rk}{\operatorname{rk}}

\newcommand{\Gal}{\operatorname{Gal}}

\newcommand{\abcproof}[1]{\hfill\textup{\small\hyperref[#1]{Proof in Section~\ref*{#1}.}}}
\tikzset{block/.style={draw,rounded corners=2pt,inner sep=4pt,align=center,font=\small,text width=38mm,minimum height=11mm},ext/.style={block,dashed,draw=citeblue},hyp/.style={block,draw=urlgreen,densely dotted,thick},main/.style={block,thick,fill=black!5},arr/.style={-{Stealth[length=2mm]},line width=.55pt}}
\newcommand{\legendtext}{\par\smallskip{\footnotesize Blue dashes mark external results. Green dots mark hypotheses. Thin borders mark internal steps and heavy borders mark main results. Arrows point to consequences.\par}}
\usepackage{etoolbox}
\makeatletter
\patchcmd{\@setauthors}{\endtrivlist}{\par\smallskip{\normalfont\small Research manuscript\par}\endtrivlist}{}{\PackageError{common}{Author subtitle not inserted}{}}
\makeatother
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Independent researcher, Medellín, Colombia}
\author[V. Men\dj{}u\v{s}i\'{c}]{Vedran Men\dj{}u\v{s}i\'{c}}
\date{January 1, 2027.}
\allowdisplaybreaks[2]

\newcommand{\Cl}{\operatorname{Cl}}
\newcommand{\Gen}{\mathcal G}
\newcommand{\Disc}{\operatorname{disc}}

\newcommand{\cyc}{\mathbf C}
\newcommand{\N}{\mathrm N}
\title[Ramification and relative genus groups]{Ramification by Frobenius class and relative genus groups in families of elementary abelian extensions}
\hypersetup{pdftitle={Ramification by Frobenius class and relative genus groups in families of elementary abelian extensions},pdfsubject={Research manuscript}}
\begin{document}
\begin{abstract}
We construct families of elementary abelian \(p\)-extensions over a number field containing the \(p\)-th roots of unity, counted as distinct fields by absolute discriminant. The defining binary forms have the same degree divisible by \(p\) and irreducible factors of degree at most five. The normalized logarithms of the ramification products have the ordered uniform simplex law. Independently, the numbers of ramified primes of each Frobenius type have a joint Gaussian limit with convergence of all fixed moments. We determine the ordinary relative genus group on a density-one subset, including the contribution of the base class group. The correction depends on which virtual units become powers in all the root fields. For norm forms we descend from the cyclotomic field to arbitrary bases. Over the rationals we allow irreducible factors through degree six. The underlying exact genus formula works over arbitrary number fields without a roots-of-unity hypothesis. We give a quadratic example in which the order-four part persists and another in which it disappears. Both alternatives occur with the same elliptic curve, rank growth and normalization of the ramification count.
For families specified by inertia lines we give relative counts for prescribed Frobenius types with arbitrarily unequal line sizes. For fixed line configurations on the iterated logarithm scale we determine the joint law of the ordered sizes and their iterated logarithmic ratios, including vanishing parameters. We also treat simultaneous form values at a common parameter pair, allowing arbitrary positive individual degrees under the factor bound.
For the latter family we count distinct fields incident to labeled tuples of marked ramified primes. The estimate has a relative power saving uniformly in tuples of bounded norm product, with a range depending on the total degree. Other primes may ramify. For rational forms with sextic factors we obtain a logarithmic saving in a logarithmic product range. After prescribing marks we approximate all remaining ramification labels up to a subpower cutoff in total variation. This gives relative estimates for exact small-prime counts by Frobenius class, including some events of vanishing probability.

\end{abstract}
\maketitle
\vspace{-13pt}
\begingroup
\setcounter{tocdepth}{1}
\tableofcontents
\endgroup

\section{Introduction}
A ramified prime can contribute to the size of a genus group while failing to detect a class of the base field. For example, if every prime that divides a binary form to order one splits in a particular unramified quadratic extension, the corresponding quadratic character cannot be tested by these primes. The resulting constraint can change the elementary divisors of a genus group even when its size is known.

For a finite abelian extension \(L/K\), let \(M\) be the largest abelian extension of \(K\) containing \(L\) that is unramified over \(L\) at finite places and split at all real places of \(L\). We study \(\Gen(L/K)=\Gal(M/L)\), the ordinary relative genus group. We use additive notation for abelian groups and write \(\cyc_n=\Z/n\Z\). The genus problem goes back to the work of Fr\"ohlich and Furuta \cite{froh,fur}. The distribution of genus numbers in abelian extensions of fixed group is treated by Frei, Loughran and Newton \cite{fln}. Miller \cite{miller} studies ramification counts in discriminant order. A general framework for multivariate prime-divisor laws appears in El-Baz, Loughran and Sofos \cite{els}. Our measure is uniform on a family selected by form values. A statement holding for almost all extensions in the ambient family need not hold for this measure.

Corollary~\ref{exactpair8} gives two families with rank growth on the same curve and distinct genus exponents even though the size formula and the leading mean and variance of the ramification count agree. Prescribing two more primes makes the distinction exact for every field. The construction builds on the single-form argument of \cite[Section 5]{iib} and the product count over number fields in \cite[Section 10]{iia}. The quadratic rational case in \cite[Section 13]{vi} refines the total ramification count for a particular elliptic curve. In the families defined by form values, the prime \(p\), base field, form degrees and Frobenius sampling may vary between applications but remain fixed in each limit. In particular the correction at the base class group is invisible over \(\Q\).

\subsection{Families and random variables}
Fix a prime \(p\), a number field \(K\supset\mu_p\), an integer \(m\ge1\) and separable binary forms \(G_i\in K[u,v]\), \(1\le i\le m\), each of degree \(r\ge4\) divisible by \(p\). Suppose each irreducible factor has degree at most five over \(K\). At a finite set of places including those above \(p\) and the real places prescribe, independently for each block, a class of a nonzero local value modulo \(p\)-th powers. A block consists of one generator and its pair of parameters.

For ideals and field elements write \(\N\) for the absolute ideal norm and the field norm to \(\Q\), respectively. Write \(\Disc L\) for the absolute discriminant of \(L\). Write \(C=\Cl(K)\) for the ordinary ideal class group and define
\[
 \mathcal V=\{\alpha\in K^\times:v(\alpha)\equiv0\bmod p
       \text{ for all finite }v\}/K^{\times p},
 \qquad U=\mathcal O_K^\times/\mathcal O_K^{\times p}.
\]
Sending \((\alpha)=\mathfrak b^p\) to \([\mathfrak b]\) gives the exact sequence
\[
 0\longrightarrow U\longrightarrow\mathcal V
 \xrightarrow{\rho} C[p]\longrightarrow0 .
\]
Indeed every class killed by \(p\) has such a representative, and a principal \(\mathfrak b\) leaves a unit after division by a \(p\)-th power. These are finite vector spaces by the unit and class number theorems. Let \(E/K\) be a fixed finite Galois extension containing the splitting fields of the forms and all \(K(\sqrt[p]{\alpha})\) for \(\alpha\in\mathcal V\). Put \(G=\Gal(E/K)\).

Enlarge the finite exceptional set \(S\) as in Section~\ref{construction}, including all primes ramifying in \(E\). Fix local data at each additional place. At every place in \(S\) the resulting local compositum is fixed. For a finite \(v\in S\) write \(t_v\) for its degree over \(K_v\) and \(\delta_v^{\rm disc}\) for the valuation of its relative discriminant ideal in \(K_v\). Set
\[
 C_0=|\Disc K|^{p^m}
 \prod_{\substack{v\in S\\ v\ {\rm finite}}}
   (\N v)^{(p^m/t_v)\delta_v^{\rm disc}}.
\]
A Galois extension of degree \(p^m\) with this completion has \(p^m/t_v\) places above \(v\), explaining the multiplicity in the discriminant tower formula. Away from \(S\) each block will have a nonempty set \(T_i\) of ramified primes, pairwise disjoint across blocks. Set
\[
 z_i=\prod_{v\in T_i}\N v,\qquad
 a=(p-1)p^{m-1},\qquad
 W=(X/C_0)^{1/a},
\]
where \(X\) is the absolute discriminant bound. We impose \(1<z_1<\cdots<z_m\). The tuple of sets will be recovered from the field.

For a conjugacy class \(c\subset G\), let \(f_i(c)\) denote the number of projective zeros of \(G_i\) fixed by a representative of \(c\). Define
\[
 \lambda_{ic}=\frac{|c|}{|G|} f_i(c),\qquad
 N_{ic}=\#\{v\in T_i:\operatorname{Frob}_v=c\}.
\]
Frobenius here is the conjugacy class in the auxiliary field \(E\), where \(v\) is unramified. We use natural logarithms.

\begin{introtheorem}[Distinct fields and two scales]\label{eightA}
Counting up to \(K\)-isomorphism in a fixed algebraic closure, there is a fixed family of distinct fields \(L=K(\sqrt[p]{G_i(u_i,v_i)}:1\le i\le m)\) of group \(\cyc_p^m\), with the indicated local data and disjoint from any prescribed fixed finite extension, with
\[
 \#\{L:|\Disc L|\le X\}
 \sim c_* X^{2/(ra)}(\log X)^{m-1},\qquad c_*>0.
\]
Under uniform sampling of these fields, put \(\ell_X=\log\log X\). The following variables converge jointly as \(X\to\infty\),
\[
 \left(\left(\frac{\log z_i}{\log W}\right)_i,\
       \log\frac{W}{\prod_i z_i},\
       \left(\frac{N_{ic}-\lambda_{ic}\ell_X}
       {\sqrt{\lambda_{ic}\ell_X}}\right)_{\lambda_{ic}>0}\right).
\]
The limits are independent, with respective laws given by the increasing rearrangement of a uniform point of the simplex \(\sum x_i=1,\ x_i\ge0\), an exponential of rate \(2/r\), and independent standard normals. All fixed mixed moments converge. If \(\lambda_{ic}=0\), then \(N_{ic}=0\).
\abcproof{distribution}
\end{introtheorem}
For \(m=1\) the simplex is a single point. The exponential variable equals \(a^{-1}\log(X/|\Disc L|)\). The count is an asymptotic for the selected family, without a claim of exhaustiveness among all fields represented by the forms.

\subsection{The correction from the base}
For each \(v\in S\) let \(I_v\) be the local inertia image for the prescribed compositum, using the sign image at a real place. On a virtual unit \(\alpha\) evaluate local reciprocity after removing the \(p\)-divisible valuation. This gives a map \(\epsilon_S:\mathcal V\to\bigoplus_{v\in S} I_v\). It is independent of the local uniformizer since the target has exponent \(p\). Define
\[
 \begin{split}
 B&=\{\alpha\in\ker\epsilon_S:
       \alpha\in K(\xi)^{\times p}
       \text{ for every projective root }\xi\text{ of every }G_i\},\\
 b_U&=\dim U-\dim(U\cap B),\qquad
 b_I=\sum_{v\in S}\dim I_v,\qquad
 R=\sum_{i,c}N_{ic}.
 \end{split}
\]
A root at infinity has field \(K\). All vector space dimensions in the genus calculation are over \(\F_p\). For \(j\ge1\) put \(C_j=C[p]\cap p^{j-1}C\) and \(d_j=\dim C_j-\dim(C_j\cap\rho(B))\).

\begin{introtheorem}[Elementary divisors of the relative genus group]\label{eightB}
With probability tending to one in Theorem~\ref{eightA}, the following formulas hold simultaneously for all \(j\ge1\),
\[
 |\Gen(L/K)|=|C|p^{R+b_I-b_U-m},\qquad
 |p^j\Gen(L/K)|=|p^j C|p^{d_j}.
\]
The prime-to-\(p\) part is isomorphic to that of \(C\). If one form has a rational projective zero, write \(C[p^\infty]\simeq\bigoplus_{i=1}^f\cyc_{p^{a_i}}\) with \(a_i\ge1\). Then with probability tending to one
\[
 \Gen(L/K)[p^\infty]\simeq
 \cyc_p^{R+b_I-\dim U-m-f}\oplus
 \bigoplus_{i=1}^{f}\cyc_{p^{a_i+1}}.
\]
For \(b\) the sum of the numbers of irreducible factors of the forms over \(K\), the \(p\)-rank centered by \(b\ell_X\) and scaled by \(\sqrt{b\ell_X}\) converges to a standard normal, jointly with the first two limits of Theorem~\ref{eightA} and independently of them. All fixed mixed moments in this last assertion converge.
\abcproof{detection}
\end{introtheorem}
The first formula alone is a genus-number calculation. The other powers distinguish, for example, a cyclic group of order four from two factors of order two. The exact formula used to prove the result, Proposition~\ref{exacteight}, applies even when \(K\) does not contain \(\mu_p\).

\subsection{Bases without roots of unity}
In this subsection \(K\) is any number field, \(K'=K(\mu_p)\), \(h=[K':K]\), \(\Delta'=\Gal(K'/K)\), and \(\chi:\Delta'\to\F_p^\times\) is the cyclotomic character. For \(\sigma\in\Delta'\) let \(w_\sigma\in\{1,\ldots,p-1\}\) represent \(\chi(\sigma)^{-1}\). Given binary forms \(F_i\) over \(K'\) of common degree \(d_0\), put
\[
 G_i=\prod_{\sigma\in\Delta'}\sigma F_i,\qquad
 H_i^*=\prod_{\sigma\in\Delta'}(\sigma F_i)^{w_\sigma},
 \qquad r=h d_0 .
\]
The \(G_i\) are used for counting, the \(H_i^*\) for Kummer theory. At exceptional finite places choose primitive pairs over the completions of \(K\) giving nonzero values and fix sufficiently small neighborhoods so that the classes of \(H_i^*\) over the completions of \(K'\) and the valuations of \(G_i\) are constant locally. At infinity use small open patches. Require the auxiliary Galois extension \(E\) also to contain \(K'\).

\begin{introtheorem}[Cyclotomic descent and larger factors]\label{desc9}
Suppose \(r\ge4\), the \(G_i\) are separable, and all their irreducible factors over \(K\) have degree at most five, or at most six when \(K=\Q\). If \(h=1\), assume \(p\mid d_0\). For \(h>1\) no divisibility condition on \(d_0\) is needed. There is a selected family of \(\cyc_p^m\)-extensions \(L/K\) with
\[
 LK'=K'\big(\sqrt[p]{H_i^*(u_i,v_i)}:1\le i\le m\big).
\]
The counting formula, distributions, disjointness and mixed moments of Theorem~\ref{eightA} hold with \(r=h d_0\) and the roots of the \(G_i\). Theorem~\ref{eightB} holds with the same root fields and with the descended local extensions defining the inertia at the exceptional places.
\abcproof{descproof9}
\end{introtheorem}

Over \(\Q\) this permits \(p=3,5,7\) with respective block degrees \(d_0=2,1,1\). Use distinct nonconjugate primitive elements of \(K'\) as the affine roots of \(F_i\). The degree constraint applies to the irreducible factors of the norm form. The result over \(\Q\) also extends the case \(p=2\) to sextic factors.

\subsection{An intrinsic family with arbitrary Frobenius conditions}
There is a second way to keep the root information and dispense with the degree bound. We impose the local conditions on the ramified primes themselves. This counts a different set of fields. In particular a solution modulo every ramified prime need not arise from one global value of a form. The distribution in the new family reflects the densities of the allowed primes.

Let \(K\) be any number field. Fix \(1\le r_0\le m\) and a subgroup \(C_\natural\) of \(C=\Cl(K)\) containing \(pC\), of index \(p^{m-r_0}\). Let \(E/K\) be finite Galois, containing \(K'=K(\mu_p)\) and the radicals of all classes in \(\mathcal V\). Put \(G=\Gal(E/K)\). Choose \(t\) distinct lines \(L_i=\F_p l_i\) spanning \(\F_p^{r_0}\), with \(l_i\ne0\), and nonempty unions \(\mathcal D_i\) of conjugacy classes in \(G\) contained in \(\Gal(E/K')\). Fix a finite exceptional set \(S\) containing primes over \(p\), all primes ramifying in \(E\), and all \(v\) with \(\N v\le 4t(p-1)\). Write \(c_v\) for the Frobenius class outside \(S\).

Consider elementary abelian extensions of degree \(p^m\), split at all real places, unramified on \(S\), with maximal unramified subfield corresponding to \(C_\natural\). Order the distinct inertia lines at ramified primes by the increasing products \(z_i\) of the norms of primes on each line. Require strict ordering, exactly \(t\) lines, and an identification of their span with \(\F_p^{r_0}\) carrying them in order to the \(L_i\). On line \(i\) require \(c_v\subseteq\mathcal D_i\). Write \(N_{ic}\) for the count from class \(c\) on that line and \(R=\sum_{i,c}N_{ic}\).

For \(c\subseteq\mathcal D_i\) put \(\beta_{ic}=(p-1)|c|/|G|\), \(\beta_i=\sum_c\beta_{ic}\), \(\beta=\sum_i\beta_i\). Let \(P_{\rm ord}\) denote the probability of increasing coordinates in the Dirichlet law of parameters \((\beta_i)_i\), with density proportional to \(\prod_i x_i^{\beta_i-1}\) on the unit simplex. For \(t=1\) use the point mass at one. Write \(B_i\) for the subspace of \(\mathcal V\) whose radicals are fixed by every member of \(\mathcal D_i\), and \(B=\bigcap_i B_i\). Define
\[
 \mathcal H=\{\boldsymbol\alpha\in\mathcal V^{r_0}:
                  l_i^{\mathsf T}\boldsymbol\alpha\in B_i\text{ for all }i\},
 \qquad
 J=\{g\in\mathrm{GL}_{r_0}(\F_p):gL_i=L_i\text{ for all }i\}.
\]
Here the classes in \(\mathcal V\) are written additively. With \(a=(p-1)p^{m-1}\) put
\[
 Y=(X/|\Disc K|^{p^m})^{1/a},\qquad
 \mathcal C=\lim_{\sigma\downarrow1}(\sigma-1)^\beta
 \prod_{v\notin S}
 \left(1+\frac{(p-1)\#\{i:c_v\subseteq\mathcal D_i\}}{(\N v)^\sigma}\right).
\]

\begin{introtheorem}[Ordered inertia lines]\label{arrange10}
The limit \(\mathcal C\) exists and is positive. The number of distinct fields in this family of absolute discriminant at most \(X\) is asymptotic to
\[
 \frac{|\mathcal H|\,p^{-r_0\dim U}}{p^{r_0(m-r_0)}|J|}
 \frac{\mathcal C P_{\rm ord}}{\Gamma(\beta)}
 Y(\log Y)^{\beta-1}.
\]
The joint limit of
\[
 \left(\left(\frac{\log z_i}{\log Y}\right)_i,\
  \log\frac{Y}{\prod_i z_i},\
  \left(\frac{N_{ic}-\beta_{ic}\log\log Y}
   {\sqrt{\beta_{ic}\log\log Y}}\right)_{i,c}\right)
\]
is the product of the above Dirichlet law conditioned on increasing coordinates, an exponential of rate one and independent standard normals, with all fixed mixed moments. Only allowed pairs are included. Put \(W_j=C_\natural[p]\cap p^{j-1}C_\natural\). With probability tending to one, simultaneously for \(j\ge1\),
\[
 \begin{split}
 |\Gen(L/K)|&=|C_\natural|p^{R-r_0-\dim U+\dim(U\cap B)},\\
 |p^j\Gen(L/K)|&=|p^j C_\natural|
     p^{\dim W_j-\dim(W_j\cap\rho(B))}.
 \end{split}
\]
\abcproof{arrangeproof10}
\end{introtheorem}

The conductor problem with Frobenian conditions is studied by Tavernier \cite{tav10}. We use the prime-ideal form of the Frobenian viewpoint of Loughran and Matthiesen \cite{lm10}. For a related Dirichlet law on integer factorizations see Leung \cite{leung10}. Here the labels are the ordered lines of the inertia configuration. Its linear dependencies affect the constant through \(\mathcal H\) and \(J\). The class field calculation uses only the fixed-set argument of \cite[Lemmas 3.1 and 3.2]{ix10}, which is independent of the elliptic application there.

\subsection{Conditioning on exact counts}
Keep the data of Theorem~\ref{arrange10}. For every allowed pair prescribe integers \(n_{ic}\ge0\), with \(n_i=\sum_c n_{ic}>0,\ n_c=\sum_i n_{ic},\ n=\sum_i n_i\). In this count \(L\) denotes the scalar \(\log\log Y\), and the fields are left unnamed. For each conjugacy class \(c\) involved, let \(\delta_c=|c|/|G|\) and \(M_c\) be the constant term in the reciprocal prime sum through \(y\) for this class outside \(S\), after subtracting \(\delta_c\log\log y\). Write \(x_c=n_c/(L\delta_c)\) and
\[
 \Psi_Y=\frac{e^{-\gamma n/L}}{\Gamma(1+n/L)}
 \prod_c\left[e^{x_cM_c}
 \prod_{v\notin S,\ c_v=c}(1+x_c/\N v)e^{-x_c/\N v}\right],
\]
where \(\gamma\) is Euler's constant. Choose a primitive \(p\)-th root of unity \(\zeta_p\) and \(g_c\in c\), and define the linear form \(\chi_c\) on \(\mathcal V\) by \(g_c(\sqrt[p]{\xi})/\sqrt[p]{\xi}=\zeta_p^{\chi_c(\xi)}\). Collect the prescribed counts in \(\mathbf n=(n_{ic})_{i,c}\).
Let \(H(\mathbf n)\) count assignments of nonzero scalars \(s_{icj}\in\F_p\) to labeled slots satisfying
\[
 \sum_{i,c}\sum_{j=1}^{n_{ic}} s_{icj}l_i\chi_c=0
 \quad\text{in }\operatorname{Hom}(\mathcal V,\F_p^{r_0}).
\]
Conjugation only rescales each row and hence preserves this count. Let \(P(\mathbf n)\) be the increasing-order probability for a Dirichlet vector with parameters \(n_i/L\).

\begin{introtheorem}[Exact counts by line and Frobenius class]\label{exact11}
For fixed \(A>0\) assume \(1\le n_i\le A L\) for all \(i\). Uniformly over these arrays, the count in Theorem~\ref{arrange10} with \(N_{ic}=n_{ic}\) is
\[
 (1+o(1))
 \frac{p^{r_0\dim C[p]} H(\mathbf n)}
 {p^{r_0(m-r_0)}|J|\prod_{i,c} n_{ic}!}
 \frac{nY L^{n-1}}{\log Y}\,
 \Psi_Y P(\mathbf n)\prod_c \delta_c^{n_c}.
\]
A zero scalar count means exact impossibility. Along possible arrays with \(n_i/L\to a_i>0\) for every line, the normalized logarithms of the ordered products converge to the Dirichlet law with parameters \(a_i\) conditioned on increasing order. The logarithmic slack \(\log(Y/\prod_i z_i)\) then converges independently to an exponential of rate one. The genus formulas of Theorem~\ref{arrange10} hold exactly with only the types of positive count used to define \(B\).
\abcproof{exactproof11}
\end{introtheorem}

Corollary~\ref{cube19} treats the boundary of this law for fixed
configurations. When several \(n_i/L\) tend to zero, the order
can have probability tending to zero. In that case the corollary
resolves the relative sizes of the initial lines by ratios of
iterated logarithms, and gives exponential moments of the slack
throughout their range of convergence.

\subsection{An unbounded number of ordered lines}
Use the intrinsic family above. Keep \(K,p,E\) fixed and permit \(m,r_0,t\), the arrangement of distinct spanning lines, the unramified quotient, the class counts and \(S\) to vary subject to their stated requirements. We use the following positive integral \(\mathcal J\). Put \(T=\log Y\) and, for the intrinsic family, use \(W=\exp(T^\alpha)\) as the norm cutoff, with \(0<\alpha<1\). In each of the \(n_{ic}\) labeled slots use either a prime of class \(c\) outside \(S\) through norm \(W\) with counting measure, or a real variable \(x>W\) with measure \(\delta_c\,dx/\log x\). Use the norm for \(x\) in a prime slot. Sum and integrate over distinct discrete primes with product of all \(x\)'s at most \(Y\) and with the \(t\) line products strictly increasing.

\begin{introtheorem}[Growing arrangements]\label{growing12}
Put \(b_i=\max_{j\le i} n_j\) and \(M=\sum_{i=1}^t b_i\). Suppose \(T\to\infty\), each line is occupied and
\[
 |S|\le \exp(T^\alpha/2),\qquad
 n\log(2T)=o(T^{\alpha/2}),\qquad \limsup MT^{\alpha-1}<1.
\]
Uniformly for all these data the field count with the prescribed array is
\[
 \frac{p^{r_0\dim C[p]} H(\mathbf n)\mathcal J}
 {p^{r_0(m-r_0)}|J|\prod_{i,c} n_{ic}!}
 (1+O(\exp(-c_0 T^{\alpha/2}))),\quad c_0>0.
\]
The exact genus formulas in Theorem~\ref{exact11} persist. In particular \(n\le T^{1/4-\epsilon}\) is allowed for arbitrary \(t\le n\) with \(\alpha=1/2\) and fixed \(0<\epsilon<1/4\), since \(M\le nt\). For nondecreasing occupancies or bounded largest-to-smallest ratio, \(M=O(n)\), and \(\alpha=2/3\) permits \(n\le T^{1/3-\epsilon}\) for \(0<\epsilon<1/3\).
\abcproof{growproof12}
\end{introtheorem}
This extends the count beyond fixed-dimensional simplex limits. It does not assert a Dirichlet approximation in a dimension tending to infinity.

\subsection{Varying the field that specifies the colors}
In Theorem~\ref{growing12} let even the base \(K\), the prime \(p\)
and the Galois field \(E/K\) vary subject to the same algebraic
conditions at each parameter value. Use the notation
\[
 d_E=[E:\Q],\quad B_E=\log(3|\operatorname{disc}E|d_E^{d_E}),
 \qquad H_E=\min(T^\alpha/B_E,\sqrt{T^\alpha/d_E}).
\]
If there is an exceptional zero \(\beta_E\) as in
\cite[Theorem 1.1]{tz13}, put \(\kappa=1-W^{\beta_E-1}\)
and replace each continuous slot of class \(c\) in \(\mathcal J\)
by the measure
\[
 \delta_c(1-\theta_c x^{\beta_E-1})\,dx/\log x ,
\]
with the sign of that theorem. Otherwise, including \(E=\Q\), use
\(\kappa=1\) and the original measure. Denote the resulting integral
by \(\mathcal J^{\rm exc}\).

\begin{introtheorem}[Moving Frobenius classes]\label{colors13}
The formula of Theorem~\ref{growing12} holds with
\(\mathcal J^{\rm exc}\) and relative error \(O(\exp(-c_1H_E))\)
for an absolute \(c_1>0\) if
\[
 |S|\le e^{T^\alpha/2},\quad
 \limsup M T^{\alpha-1}<1,\quad n\log(2Td_E/\kappa)=o(H_E).
\]
A sufficient substitute for the last condition is
\(n(\log(2T)+B_E)=o(H_E)\). In particular if \(B_E\ll T^{1/12}\)
and the deletion bound holds, one may take \(n\le T^\omega\)
for arbitrary orders and \(0\le\omega<3/16\) with \(\alpha=5/8\),
or for \(M=O(n)\) and \(0\le\omega<1/4\) with \(\alpha=3/4\).
\abcproof{colorproof13}
\end{introtheorem}

\subsection{A larger range for the intrinsic family}
Keep the algebraic requirements of Theorem~\ref{colors13}.
Write \(n_*=\max_i n_i\), take \(W=\exp U_0,\ U_0\to\infty\), and set
\(H_*=\min(U_0/B_E,\sqrt{U_0/d_E})\).
For \(t=1\) use \(\mathcal J_*=\mathcal J^{\rm exc}\) at this
cutoff. For \(t>1\) sum exactly over the initial lines of product
at most \(W^{n_*}\), using distinct permitted prime ideals with
the indicated class counts in labeled slots. In all later lines
require the product of the line to exceed \(W^{n_*}\) and use
the mixed measure of \(\mathcal J^{\rm exc}\) at \(W\).
Sum over all prefix lengths including zero and \(t\), preserving
discrete distinctness, the total budget and strict order.

\begin{introtheorem}[Relative counts for many slots]\label{many14}
For any fixed \(0<\epsilon<1\) the conclusion of
Theorem~\ref{growing12} holds with \(\mathcal J_*\)
and relative error \(O_\epsilon(e^{-aH_*})\) for an absolute
\(a>0\) if
\[
 |S|\le e^{U_0/2},\qquad t n_* U_0\le(1-\epsilon)T,\qquad
 \log(2T)=o(H_*).
\]
For instance let \(B_E\ll T^\xi\), \(0\le\xi<1\), and let the
number of exclusions be at most polynomial in \(T\).
The range \(n\le T^\omega\) is available for
\[
 0\le\omega<(1-\xi)/2\quad\text{in general},\qquad
 0\le\omega<1-\xi\quad\text{if }t n_*=O(n).
\]
These are bounds on the number of slots subject to
existence of the specified arrangements.
\abcproof{manyproof14}
\end{introtheorem}
At \(\xi=1/12\) these exponents reach every value strictly
below \(11/24\) and \(11/12\), respectively. The price of
the larger range is the exact treatment of a prefix. In the
power ranges just given the required prime list can still stop
at \(\exp(o(T))\). This bound concerns norms and does not estimate the time for enumerating all discrete prefixes.

\subsection{Arbitrarily unequal line sizes}
Define \(\mathcal J_\dagger\) by the following refinement
of \(\mathcal J_*\). In several lines subtract the log product
of the exact prefix and \(n_*U_0\) for each later line from
\(T\). With one line subtract the sum of the frozen log norms
and \(U_0\) for each remaining slot. Keep fully discrete terms
exact. If slots remain, discard a nonpositive remainder, enumerate
completions exactly for a remainder strictly between zero and one,
and retain the mixed rule for a remainder at least one. Always
impose the previous strict order and distinctness conditions.

\begin{introtheorem}[Relative counts without a balance condition]\label{lines15}
Under the algebraic requirements of Theorem~\ref{colors13},
let \(U_0,T\to\infty\), \(|S|\le e^{U_0/2}\) and
\(\log(2T)=o(H_*)\). The conclusion of Theorem~\ref{growing12}
holds with \(\mathcal J_\dagger\) and relative error
\(O(\exp(-aH_*))\) for an absolute \(a>0\), for all arrays.
If \(B_E\ll T^\xi,\ 0\le\xi<1\), with at most polynomially
many excluded places, a prime list through \(\exp(o(T))\)
suffices whenever
\[
 n_*\le T^\omega,\qquad 0\le\omega<1-\xi.
\]
In particular \(n\le T^\omega\) suffices for every shape.
For a single line the list bound holds without the size condition.
\abcproof{linesproof15}
\end{introtheorem}
At \(\xi=1/12\) this gives the exponent range below \(11/12\)
even when the largest line is much larger than the average.
The assertion concerns the intrinsic family and does not imply
that an arrangement exists with every prescribed size.

\subsection{Marked primes of simultaneous form values}

We now impose the Frobenius tests on actual values of forms.
The same pair of parameters is used for every generator.
This allows correlations between the values and changes the
counting problem. We count a field once for each admissible
labeled tuple of marked ramified primes. Further ramification
is allowed.

Fix \(K\supset\mu_p\) of degree \(d\) over \(\Q\), and integral
binary forms \(G_i\) of arbitrary positive degrees \(r_i\)
for \(1\le i\le m\). Assume \(F=\prod_i G_i\) is
separable of degree \(r=\sum_i r_i\ge4\), with all irreducible
factors of degree at most five over \(K\). Fix a finite Galois
extension \(E/K\) containing its splitting field. At a conjugacy
class \(c\) let \(h_i(c)\) count fixed projective zeros of
\(G_i\), and put \(h(c)=\sum_i h_i(c)\).

Take a fixed finite set \(S\) of finite primes containing those
over \(p\), of norm at most \(r+1\), ramified in \(E\), or of
bad reduction for the forms and the factorization of \(F\).
Outside \(S\) the reduced projective roots are distinct and
the scalar factors are units. Fix one primitive pair of residues
modulo an ideal \(\mathfrak m\) supported exactly on \(S\),
to sufficient depth to prescribe the valuations and local
power classes of all the nonzero values there. The prescriptions
must come from a common primitive local pair at each place.
As this is imposed directly, the degrees need not be divisible
by \(p\).

Take a small open patch with compact closure and piecewise
smooth boundary on \(|\N F|=1\) in \((K\otimes_\Q\R)^2\).
Require constant signs at real places, disjointness from its
images under nonidentity \(K\)-linear automorphisms of \(F\)
and that a unit ratio of two \(F\)-values in the patch be one.
Write \(\Omega\) for its dilations by \(0<t\le1\). In this
subsection \(B\) is a positive real scale and \(Y\) bounds
only the product of the marked norms.

Use integral pairs \(x\in B\Omega\) in the chosen congruence
class with \(F(x)\) squarefree outside \(S\) and each \(G_i(x)\)
divisible by some prime outside \(S\). Form
\[
 L_x=K(\sqrt[p]{G_i(x)}:1\le i\le m).
\]
Write \(a=(p-1)p^{m-1}\), let \(a_v=v(F(x))\) for \(v\in S\)
and use the local discriminant factor \(C_0\)
defined before Theorem~\ref{eightA} with these local data.
Put
\[
 C_F=C_0\prod_{v\in S}(\N v)^{-aa_v},
 \qquad X=C_F B^{dra}.
\]
This is the exact discriminant cutoff on the resulting family.

A mark in block \(i\) is a prime \(v\notin S\) such that
\(v(G_i(x))=1\). All marked ideals are distinct. For each \(i\)
specify a positive number of labeled slots, each with a prescribed
Frobenius class \(c\) in \(E/K\). Impose strict increase of the
products of the marked norms across the blocks, and a total
product at most \(Y\). For one fixed tuple write \(P\) for
that product. Also allow the empty tuple with \(P=1\) and no
order tests. A field and tuple are counted once if there exists
a representation realizing them together.

For \(q=\N v,\ c=c_v\), define
\[
 \delta(c,q)=1-q^{-2}-h(c)(q-1)/q^3,\qquad
 w_i(c,q)=\frac{h_i(c)(q-1)^2}{q^3\delta(c,q)}.
\]
Let \(w(\mathbf v)\) be the product of the slot weights, with
empty product one. Put
\[
 \Delta_F=\frac{\operatorname{vol}(\Omega)}
 {\operatorname{covol}(\mathcal O_K^2)(\N\mathfrak m)^2}
 \prod_{v\notin S}\delta(c_v,\N v),\qquad
 b_r=\min\left\{\lambda_F,1-\frac{3}{2\sqrt r}\right\}.
\]
Here \(\lambda_F\) equals \(1/3\) if \(F\) has an irreducible
quintic factor over \(K\), and \(1/2\) otherwise.
For the nonempty array define \(\mathcal M_F\) by the rule
of \(\mathcal J_\dagger\) above, using \(m\) blocks with the
specified slots and multiplying every discrete or continuous
slot of norm \(q\) by \(w_i(c,q)\). Use the same weights in
exact completions. The continuous variable \(q\) here is real.
The cutoff is \(W=\exp U_0\), and the parameters \(T=\log Y\)
and \(H_*\) are as in Theorem~\ref{lines15}. No scalar count
or permutation divisor occurs in this definition.

\begin{introtheorem}[A common parameter pair and prescribed marks]\label{marks16}
We have \(\Delta_F>0\). For any fixed \(0<\eta<d b_r\), let
\(1\le Y\le B^{d b_r-\eta}\) and
\(\nu=\min(\eta/2,1/4)\). Uniformly for each admissible marked
tuple, the number of distinct fields realizing it is
\[
 \Delta_F B^{2d}w(\mathbf v)\big(1+O_\eta(B^{-\nu})\big).
\]
For the empty tuple this counts the distinct fields themselves.
For nonempty arrays let \(Y,U_0\to\infty\) and
\(\log(2T)=o(H_*)\). The number of incidences of fields and
labeled tuples is
\[
 \Delta_F B^{2d}\mathcal M_F
 \left(1+O_\eta(B^{-\nu}+\exp(-c_*H_*))\right)
\]
for an absolute \(c_*>0\). A zero main term gives exact zero.
The same relative comparison holds after restriction to any
event on the frozen discrete data, uniformly even for events of
vanishing positive probability.
\abcproof{markproof16}
\end{introtheorem}

One has \(b_4=1/4\). Without a quintic factor the exponent reaches
\(1/2\) at \(r=9\). With such a factor it reaches \(1/3\) at \(r=6\).
For example \(Y\le B^{1/40}\) gives a relative power error
\(O(B^{-1/16})\) before summation over tuples. A marked tuple
can omit primes on every line. The theorem does not prescribe
the full ramification support of a value.
Proposition~\ref{power19} extends the quintic direction estimate
to normalized values with multiplicities and large power divisors.
Corollary~\ref{linear16} applies the marked counting result to a degree-sixteen
family with rank growth and an exact ordinary genus group.

\subsection{All small ramified primes at a common pair}

Keep the data of Theorem~\ref{marks16}. We allow a second
case in which \(K=\Q\), \(p=2\) and the largest irreducible
factor degree is six. In this case fix
\(0<\alpha<\kappa=0.7043\). For the two cases define
\[
 (Y_{\max},\epsilon_B)=
 \begin{cases}
 (B^{db_r-\eta},B^{-\nu}) &\text{in Theorem~\ref{marks16}},\\
 ((\log B)^\alpha,(\log B)^{-(\kappa-\alpha)/2})
     &\text{in the sextic case}.
 \end{cases}
\]
Use the parameters of that theorem in the first line only.
For each tuple with \(P\le Y_{\max}\) and positive weight,
select one realizing pair for each field incident to that tuple.
A prime \(v\) outside \(S\) and the tuple has label \(i\)
if it divides \(G_i\) at the selected pair and label zero
if it is unramified. Write \(\mathcal L_y\) for the law of all
these labels up to norm \(y\) under uniform choice of field.
The comparison law \(\mathcal R_y\) makes the labels independent
across primes, assigning probability \(w_i(c_v,\N v)\) to
label \(i\) and the remaining probability to zero.

\begin{introtheorem}[Ramification after prescribing marks]\label{allmarks20}
In the sextic case both conclusions of Theorem~\ref{marks16}
hold for \(Y\le Y_{\max}\) with \(\epsilon_B\) replacing
\(B^{-\nu}\). In both cases for \(3\le y\le B\), setting
\(u=\log B/\log y\), one has
\[
  \|\mathcal L_y-\mathcal R_y\|_{\rm TV}
       \ll \epsilon_B+\exp(-c_0u\log(2+u))
\]
for some \(c_0>0\). Total variation is the supremum over
events. The estimate is uniform in the tuple, including the
empty tuple, and in the choice of realizing pairs.
\abcproof{allmarksproof20}
\end{introtheorem}
Thus a single comparison controls every event on the primes
up to \(B^{o(1)}\), even when their product exceeds the
individual tuple range. Corollary~\ref{rarecounts20} gives
relative asymptotics for exact counts by type in this range
at a specified cutoff. The labels distinguish blocks in one
representation. Only the set of ramifying primes is intrinsically
specified by the field without a choice of representation.

\section{Proof strategy and dependencies}
\begin{center}
\begin{tikzpicture}
\node[block] (u) at (-4.65,0) {Square divisors\\Lemma~\ref{tail16}};
\node[block] (v) at (0,0) {Local weights\\Lemma~\ref{local16}};
\node[main] (w) at (4.65,0) {Marked fields\\Theorem~\ref{marks16}};
\draw[arr](u)--(v);
\draw[arr](v)--(w);
\end{tikzpicture}
\end{center}
\begin{center}
\begin{tikzpicture}
\node[block] (u) at (-4.65,0) {Boundary rule\\\cite[Theorem H]{ix10}};
\node[block] (v) at (0,0) {Scalar division\\Section~\ref{linesproof15}};
\node[main] (w) at (4.65,0) {Unequal lines\\Theorem~\ref{lines15}};
\draw[arr](u)--(v);
\draw[arr](v)--(w);
\end{tikzpicture}
\end{center}
\begin{center}
\begin{tikzpicture}
\node[ext] (a) at (-4.65,0) {Cell comparison\\\cite[Theorem G]{ix10}};
\node[block] (b) at (0,0) {Scalar count\\Theorem~\ref{exact11}};
\node[main] (c) at (4.65,0) {Ordered lines\\Theorem~\ref{many14}};
\draw[arr](a)--(b);
\draw[arr](b)--(c);
\end{tikzpicture}
\end{center}

\begin{center}
\begin{tikzpicture}
\node[ext] (a) at (-4.65,0) {Ordered count\\\cite[Lemma 9.5]{ix10}};
\node[block] (b) at (0,0) {Scalar assignments\\Theorem~\ref{exact11}};
\node[main] (c) at (4.65,0) {Moving classes\\Theorem~\ref{colors13}};
\draw[arr](a)--(b);
\draw[arr](b)--(c);
\end{tikzpicture}
\end{center}

\begin{center}
\begin{tikzpicture}
\node[block] (a) at (-4.65,0) {Ordered slots\\\cite[Lemma 9.3]{ix10}};
\node[block] (b) at (0,0) {Scalar count\\Theorem~\ref{exact11}};
\node[main] (c) at (4.65,0) {Growing lines\\Theorem~\ref{growing12}};
\draw[arr](a)--(b);
\draw[arr](b)--(c);
\end{tikzpicture}
\end{center}
The exact scalar identity multiplies the analytic count. Symmetry then gives Corollary~\ref{equal12}.
Theorem~\ref{exact11} uses the exact class field calculation of Theorem~\ref{arrange10}. The ordered prime estimate of \cite[Lemma 9.1]{ix10} replaces the signed limit argument because the scalar sum is now constant for each array.
\begin{center}
\begin{tikzpicture}
\node[ext] (a) at (-4.6,0) {Form sieve\\\cite{iib,iia}};
\node[ext] (b) at (0,0) {Prime densities\\\cite{mert}};
\node[ext] (c) at (4.6,0) {Class field theory\\\cite{neuk}};
\node[block] (d) at (-4.6,-2) {Fields in boxes\\Lemma~\ref{boxeight}};
\node[block] (e) at (0,-2) {Prime counts\\Lemma~\ref{gauseight}};
\node[block] (f) at (4.6,-2) {Class extension\\Prop.~\ref{exacteight}};
\node[main] (g) at (-4.6,-4) {Two scales\\Theorem~\ref{eightA}};
\node[block] (h) at (0,-4) {Root fields\\Lemma~\ref{rooteight}};
\node[main] (i) at (4.6,-4) {Genus group\\Theorem~\ref{eightB}};
\foreach \u/\v in {a/d,b/e,c/f,d/g,e/g,b/h,h/i,f/i,g/h}
\draw[arr] (\u)--(\v);
\end{tikzpicture}
\legendtext
\end{center}
Theorem~\ref{allmarks20} combines the local fractions from
Lemma~\ref{local16} with a sieve for vectors of prime labels
adapted from \cite[Lemma~7.12]{iib}. In the rational sextic case
we sieve a finite range first and use Lemma~\ref{tail9} once on
the entire set of rejected pairs. This avoids summing the
logarithmic error over many auxiliary divisibility conditions.

Theorem~\ref{desc9} uses the arguments of Theorems~\ref{eightA} and~\ref{eightB}, with Lemma~\ref{tail9} replacing the large-square estimate over the rationals and Kummer descent replacing direct adjoining of radicals. First we count in boxes before enforcing the discriminant cutoff. We then condition on a finite sieve, prove a moment estimate for the remaining prime divisors, and remove the cutoff on the sieve. The size of each block matters for the count of fields, but its double logarithm differs little from \(\ell_X\) outside negligible boxes. Finally a finite test of virtual units identifies the class group extension. In particular, the proof uses a finite family of auxiliary Kummer fields of the base, independent of \(X\).

\section{Selecting the fields}\label{construction}
Put \(d=[K:\Q]\), \(\gamma=2/r\). Multiply each form by a \(p\)-th power to clear denominators. Add to \(S\) every prime at which its factorization, scalar or projective roots have bad reduction, every prime of norm at most \(r+1\), and the primes ramifying in the fixed field to be avoided. At the finite places in \(S\) choose primitive integral local pairs with nonzero value in the given class. This is possible since \(p\mid r\). By openness a fixed congruence class of pairs modulo an ideal \(\mathfrak m\) preserves primitivity at those places, these data and the corresponding valuations \(a_{iv}\). Use a common modulus supported exactly at the finite places of \(S\) for all blocks. Put \(c_i=\prod_{v\in S,\ v\ {\rm finite}}(\N v)^{-a_{iv}}\).

At infinity choose for each form a small patch with compact closure and piecewise smooth boundary on \(|\N G_i|=1\) in \((K\otimes_\Q\R)^2\), satisfying the real prescriptions. Use all positive dilations of this patch. Write \(\mathcal C_i\) for the part of radial coordinate at most one. The patch can be chosen to exclude unequal pairs related by any nonidentity \(K\)-linear automorphism of \(G_i\), since this group is finite and its nonidentity fixed loci have empty interior. Also require that two normalized values in the patch whose ratio is a unit have ratio one. The diagonal lattice of integral elements is discrete and the ratios are close to one, so this is possible.

Everywhere outside \(S\) require primitivity, squarefree values, and no prime dividing two blocks. In this region \(z_i=c_i|\N G_i(u_i,v_i)|\). We use this expression for \(z_i\) even before sieving, with the understanding that outside the accepted set it is a size variable only. Keep \(1<z_1<\cdots<z_m\). Thus each generating class has a private prime of valuation one. Valuations over the extension to be avoided still detect all nontrivial combinations. Kummer theory gives the group, degree and disjointness. The discriminant identity
\[
 |\Disc L|=C_0(\textstyle\prod_i z_i)^a
\]
follows by tame ramification of index \(p\) away from \(S\), and by the fixed local algebras at \(S\), including the base discriminant to the power \(p^m\).

\begin{lemma}[Counting in boxes]\label{boxeight}
Let \(t>1\) be fixed and use intervals \(Z_i<z_i\le tZ_i\) respecting the strict ordering and having disjoint interiors. As \(\min_i Z_i\to\infty\), the distinct field count in their product is
\[
 (\Delta+o(1))\prod_i((t Z_i)^\gamma-Z_i^\gamma),
 \qquad
 \Delta=\prod_i\frac{c_i^{-\gamma}\operatorname{vol}(\mathcal C_i)}
 {\operatorname{covol}(\mathcal O_K^2)(\N\mathfrak m)^2}
 \prod_{v\notin S}\delta_v>0 .
\]
Here \(\delta_v\) is the joint accepted fraction modulo \(v^2\). For \(Z_i\ge1\) the count even before sieving is \(O_t(\prod_i Z_i^\gamma)\). The same asymptotic applies to tuples of accepted parameters. The relative cost of imposing the sieve above norm \(B_0\) on primitive tuples tends to zero as first the smallest scale and then \(B_0\) tend to infinity. The nonprimitive tail has the same property.
\end{lemma}
\begin{proof}
For any fixed finite sieve this is lattice counting, with block radius comparable to \(Y_i^{1/d}\) for \(Y_i=Z_i^{1/r}\). At a good prime of norm \(q\), simple roots give \(1-\delta_v=O_{r,m}(q^{-2})\), including common divisors. Nonroot directions exist, so the product is positive.

We recall the uniform tail argument of \cite{iib,iia} with an additional treatment of degree five. Nonprimitive pairs at \(v\) cost \(O(Y_i^2/q^2)\) by norm separation, since a nonzero coordinate implies \(q\ll Y_i\). After imposing primitivity, the lattice for one root modulo \(v^j\), \(j=1,2\), has index \(q^j\). Two independent points over \(K\) in the region give \(2d\) independent lattice vectors of size \(O(Y_i^{1/d})\) by multiplication by an integral basis. A covering radius bound and disjoint cells then give \(O(Y_i^2/q^j)\) points. Otherwise the primitive points lie on a single \(K\)-line, with only boundedly many choices of units by the compact normalized patch. For \(j=2\) the single-line cases through \(q\le CY_i^2\) cost \(O(\pi_K(CY_i^2))=o(Y_i^2)\) by the prime ideal theorem. Larger primes can contribute squares only on quintic factors by taking norms, since distinct factors have no common primitive zeros at good primes. Lemma~\ref{five18} below, with unit content, \(A=Y_i\) and \(Z=CY_i^2\), gives \(O_\epsilon(Y_i^{1+\epsilon})\) directions in total, each costing \(O(1)\) primitive representatives. The lemma uses no counting assertion of this section. For common divisors with \(Y_i\le Y_j\), multiply the first-power estimates through \(q\le Y_i\). Above this, the first nonzero value has boundedly many such prime divisors, each costing \(O(Y_j^2/Y_i)\) in the other block. This proves the tail bounds, including when radii are quite different.

The inertia lines outside \(S\) are exactly the lines of the basis dual to the Kummer generators. Their unordered set recovers the generating lines by taking annihilators of all but one. Order them by the products of norms. If two representations give the same line, the two classes differ by a nonzero scalar in \(\F_p\). At a private prime both valuations equal one, forcing that scalar to be one. The ideals of the values coincide, by the sieve and fixed exceptional valuations. Their ratio is a unit, their radial parameters agree and the patch forces equal values. This argument handles the additional ambiguity when \(p>2\).

On \(G_i(u,v)=G_i(w,z)\), the off-line bound of \cite{iib} is \(O(Y_i^{7/4}\log^{12}(2Y_i))\) at relative height \(O(Y_i)\). The full argument for any separable form of degree at least four follows in the proof of Theorem~\ref{marks16}, using the auxiliary polynomial over a number field and the uniform bound for curves \cite{ps,bck}. Each projective quadruple has boundedly many lifts by primitivity and the unit bound. A line is either a graph of an automorphism, or has both values zero, by considering the ranks of the two projections and separability. A graph not defined over \(K\) has at most one \(K\)-point by conjugation. Thus the unequal collisions cost \(o(Y_i^2)\) per block and are negligible in the product. The recovered \(z_i\) ensure there are no collisions between disjoint ordered boxes.
\end{proof}

\section{The joint distribution}\label{distribution}
\begin{lemma}[Prime counts on sectors]\label{gauseight}
In a product of the boxes of Lemma~\ref{boxeight}, suppose
\[
 \log X/\ell_X^A\ll\min_i\log Z_i\le\max_i\log Z_i\ll\log X
\]
for a fixed \(A>0\). The standardized counts in Theorem~\ref{eightA} converge uniformly in these boxes to independent standard normals, with convergence of all fixed mixed moments.
\end{lemma}
\begin{proof}
First use a finite sieve up to fixed norm \(B_0\), enlarged to contain all the finite exceptions. Condition on one accepted joint residue vector. The blocks are then independent. Count primes in each block by divisibility of the nonzero value, regardless of any repetitions in the unsieved part. If the block has radius \(R_i=Z_i^{1/(rd)}\), its distribution modulo an auxiliary squarefree ideal \(\mathfrak a\) prime to the congruences is uniform in total variation up to
\[
 O_{t,B_0}(\N\mathfrak a/R_i)
 \quad(\N\mathfrak a\le R_i).
\]
Indeed the integer \(\N\mathfrak a\) belongs to the ideal. The combined congruence lattice has covering radius \(O_{B_0}(\N\mathfrak a)\). In each residue cell the relative boundary-volume error is bounded by the displayed expression, by the piecewise smooth boundary of the fixed annular region. Sum over residues. The same argument works with only the initial congruences.

At norm \(q\) in class \(c\) the proportion of divisible pairs is
\[
 \pi_{iv}=\frac{1+(q-1)f_i(c)}{q^2}.
\]
The first term is the origin. When \(f_i(c)=0\) the origin is excluded by the final primitivity condition. For positive \(\lambda_{ic}\), the sums of \(\pi_{iv}\) and \(\pi_{iv}(1-\pi_{iv})\) over \(B_0<q\le H_i=R_i^{1/J}\) in class \(c\), where \(J=\ell_X^{1/4}\), are both
\[
 \lambda_{ic}\log\log H_i+O_{B_0}(1)
 =\lambda_{ic}\ell_X+O_{B_0,A}(\log(2\ell_X))
\]
by Mertens' theorem for Chebotarev sets \cite{mert}. For a fixed total order \(k\), the joint raw moments in one block through this cutoff differ from the independent Bernoulli moments by \(O_{k,t,B_0}(H_i^{2k}/R_i)\). Expand into \(O_k(H_i^k)\) terms and apply the residue estimate to the product of the distinct ideals occurring in a term. Prime ideals in different classes are disjoint. Repeated occurrences of one ideal use the same indicator. The error tends to zero after multiplication by any fixed power of \(\ell_X\).

For the independent sums, the cumulants of each positive order are \(O_k(\sum\pi_{iv})\) by expansion of the Bernoulli logarithmic moment generating function. The centered normalized sums have variances tending to one and higher cumulants tending to zero. There are deterministically \(O(J)\) larger prime divisors by the norm bound \(O(R_i^{rd})\), and only \(O_{B_0}(1)\) smaller omitted primes. Both costs are \(o(\sqrt{\ell_X})\). The moment expansion or H\"older's inequality transfers the moments. This proves the joint conclusion under the finite sieve by moment determinacy of normal laws and finite mixing.

Pass first to bounded continuous tests. Lemma~\ref{boxeight} and positivity of the product density transfer the weak limit to the full sieve and then to distinct fields. For moments, the absolute moments of any fixed even order for the standardized counts are uniformly bounded already under the initial congruences, by the calculation just given. Restricting to the full sieve and keeping one representative for each field increases an upper bound for a nonnegative average by at most a fixed factor in these boxes. Apply a higher even moment for uniform integrability. This last step is needed since small total variation errors alone do not control moments.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{eightA}]
Put \(T=\log W\). With \(s_i=\log z_i\) and \(u=\sum s_i\), the continuous measure from Lemma~\ref{boxeight} is \(\Delta\gamma^m e^{\gamma u}\prod ds_i\). On \(0<s_1<\cdots<s_m\) its integral through \(u\le T\) equals
\[
 \frac{\Delta\gamma^m}{m!(m-1)!}
       \int_0^T e^{\gamma u}u^{m-1}\,du
 \sim \frac{\Delta\gamma^{m-1}}{m!(m-1)!}W^\gamma T^{m-1}.
\]
At fixed \(u\) the vector \(s_i/u\) has the ordered uniform simplex law by the change of variables. The deficit \(T-u\) converges to the stated exponential law by translation in the integral. In particular
\[
 c_*=\frac{\Delta\gamma^{m-1}C_0^{-\gamma/a}}
 {m!(m-1)!\,a^{m-1}}.
\]

Here are the details transferring the argument to fields. Partition each \(s_i\) into intervals of fixed width \(\eta>0\) beginning at zero. At total index \(l\) the trivial mass bound for a box is \(O_\eta(e^{\gamma\eta l})\). For \(m\ge2\), ties and boxes with any \(s_i<T/\ell_X^A\) have at most \(O_{m,\eta}((1+T/\ell_X^A)(1+l)^{m-2})\) choices of indices at each \(l\). Summing geometrically makes their total \(o(W^\gamma T^{m-1})\). For \(m=1\) the initial interval range is exponentially smaller. Boxes crossing the product cutoff lie between the cutoffs \(T-m\eta\) and \(T+m\eta\). On the remaining scales Lemma~\ref{boxeight} is uniform, so the upper limiting relative cost of the boundary vanishes with \(\eta\) by the integral formula. This proves the count. For bounded Lipschitz tests the variation of the size variables inside a box is \(O_m(\eta+\eta/T)\). Lemma~\ref{gauseight} applies uniformly to the prime counts there. One may first restrict \(T-u\) to a compact interval and take a finite net for the size variables. The discarded tail is bounded by a constant times \(e^{-\gamma y}\) for deficit \(>y\), by the same box sum with fixed width one. Let \(X\to\infty\) and then \(\eta\downarrow0\). This proves joint weak convergence and independence.

For mixed moments it suffices to bound marginal absolute moments of arbitrarily high fixed order, by H\"older. The proportions are bounded and the deficit has the uniform tail just proved. For the counts in the discarded small boxes we give a uniform estimate before sieving. In any one block of radius \(R_i\) the raw moment of order \(k\) of the total number of prime divisors costs
\[
 O_{k,\eta}((1+\log\log(3+R_i))^k)
\]
relative to the box volume. Indeed use cutoff \(R_i^{1/(4k)}\) in the residue calculation above, giving bounded moment error, and note that only \(O_{k,r,d}(1)\) primes exceed it. Bounded radii are handled by a fixed count. Thus standardized absolute moments of even order \(k\) cost at most \(O_{k,\eta}((1+\ell_X)^{k/2})\). Taking \(A>k+1\) makes the total cost of the small and tied boxes negligible by their index bound. For all other boxes, including partial boxes at the boundary, the bounded standardized moments before sieving in Lemma~\ref{gauseight} give a uniform upper bound on their total contribution relative to the field count. This proves uniform integrability of each requested monomial by using a higher order. Finally a prime with zero fixed roots cannot divide a primitive value. All these statements concern fixed \(m\), forms and auxiliary field.
\end{proof}

\section{The ordinary genus group over a general base}\label{classsec}
We temporarily drop the assumptions about forms and roots of unity. Let \(L/K\) be any elementary abelian extension of degree \(p^m\). Let \(I_v\) be the image of local units in \(D=\Gal(L/K)\), using the full real multiplicative group at real places and zero at complex places. Put \(A=\bigoplus_v I_v\). Evaluate elements of \(\mathcal V\) locally as above, now at every place, obtaining \(\epsilon:\mathcal V\to A\). Put \(\bar A=A/\epsilon(U)\) and define
\[
 \delta:C[p]\to\bar A,\qquad
 \delta(\rho(\alpha))=\epsilon(\alpha)\bmod\epsilon(U).
\]

\begin{proposition}[All powers of the genus group]\label{exacteight}
If the inertia images together span \(D\), then
\[
 |\Gen(L/K)|=|C|\,p^{\dim\bar A-m},\qquad
 |p^j\Gen(L/K)|=|p^j C|\,|\delta(C_j)|\quad (j\ge1).
\]
The prime-to-\(p\) part is that of \(C\). Without the spanning hypothesis the first formula remains valid. For the second, replace \(C\) and its filtration by the subgroup and filtration described in the proof.
\end{proposition}
\begin{proof}
In the ideles of \(K\), quotient by \(K^\times\) and the product of the kernels of local reciprocity on units to \(I_v\), with the above convention at infinity. The resulting finite group \(B'\) fits into
\[
 0\longrightarrow\bar A\longrightarrow B'\longrightarrow C\longrightarrow0
\]
by taking finite valuations. The only principal relations in the unit term come from global units. The group maps onto \(D\). Its class field is \(M\) by reciprocity \cite{neuk}. Indeed each local inertia image in it maps isomorphically to \(I_v\), since it is a quotient of \(I_v\) mapping onto it. This gives unramifiedness over \(L\), with real places of \(L\) split. Conversely in every abelian extension of \(K\) satisfying those conditions and containing \(L\), inertia maps injectively to \(D\), so all these local kernels act trivially. Thus \(\Gen(L/K)\) is the kernel of \(B'\to D\), proving the size and prime-to-\(p\) assertions.

Here is a calculation that also explains the role of the spanning hypothesis. Let \(H\) be the image of \(\bar A\) in \(D\), put \(A^\circ=\ker(\bar A\to H)\), and write \(C^\circ\) for the kernel of the induced surjection \(C\to D/H\). Write \(G^\circ=\Gen(L/K)\). There is a short exact sequence
\[
 0\longrightarrow A^\circ\longrightarrow G^\circ
      \xrightarrow{\ \pi\ } C^\circ\longrightarrow0 .
\]
Indeed any lift of \(c\in C^\circ\) to \(B'\) has image in \(H\), which can be cancelled by subtracting an element of \(\bar A\). The kernel of the resulting projection is precisely \(A^\circ\). This argument needs no choice of a splitting.

For \(c\in C^\circ[p]\), choose \(b\in G^\circ\) above \(c\) and put \(\partial c=pb\). This is independent of the lift because \(pA^\circ=0\). To compare it with \(\delta\), lift an ideal class \([\mathfrak b]=c\) first by an idele made from powers of local uniformizers. Its \(p\)-th power, divided by a generator of \(\mathfrak b^p\), represents \(-\delta(c)\) in \(\bar A\). Subtracting the inertia correction from this lift before taking the multiple has no effect since \(p\bar A=0\). Thus \(\partial=-\delta|_{C^\circ[p]}\) with the indicated sign convention.

For \(j\ge1\) put \(W_j^\circ=C^\circ[p]\cap p^{j-1}C^\circ\). We claim that
\[
 A^\circ\cap p^jG^\circ=\partial(W_j^\circ),\qquad
 |p^jG^\circ|=|p^j C^\circ|\,|\delta(W_j^\circ)|.
\]
If \(p^j b\in A^\circ\), the element \(p^{j-1}\pi(b)\) belongs to \(W_j^\circ\) and maps under \(\partial\) to \(p^j b\). Conversely write \(c=p^{j-1}c'\in W_j^\circ\), take a lift \(b'\) of \(c'\) in \(G^\circ\) and use \(p^{j-1}b'\) as the lift defining \(\partial c\). This gives \(\partial c=p^j b'\). The size formula follows because multiplication by \(p^j\) preserves the surjectivity onto the corresponding image. When \(H=D\), we have \(C^\circ=C\) and \(W_j^\circ=C_j\), as asserted.
\end{proof}

\section{Detection by the root fields}\label{detection}
\begin{lemma}[Which virtual units survive]\label{rooteight}
For the selected family, \(\ker\epsilon=B\) with probability tending to one. The inclusion \(B\subseteq\ker\epsilon\) holds for every member.
\end{lemma}
\begin{proof}
At \(v\in T_i\) the inertia is cyclic of order \(p\), hence the kernel of its map on local units consists precisely of the units with \(p\)-th power residue. Indeed \(v\nmid p\), principal units are uniquely \(p\)-divisible and the cyclic residue group has a unique subgroup of index \(p\). For \(\alpha\in\mathcal V\) remove its \(p\)-divisible valuation. The residue test is the triviality of Frobenius on \(K(\sqrt[p]{\alpha})\), since this extension is unramified at \(v\) and \(\mu_p\subset K\).

For a root \(\xi\), the stabilizer \(G_\xi\) fixes \(\sqrt[p]{\alpha}\) if and only if \(\alpha\) is a \(p\)-th power in \(K(\xi)\). A primitive zero modulo \(v\) implies that its Frobenius class fixes a root. Thus elements of \(B\) are never detected. If \(\alpha\in\ker\epsilon_S\setminus B\), some stabilizer contains an element acting nontrivially on the radical. Its conjugacy class \(c\) has \(f_i(c)>0\) for the corresponding form. Nontriviality on the radical is constant on this class, since the radical extension is abelian. Theorem~\ref{eightA} gives \(N_{ic}>0\) with probability tending to one. This detects \(\alpha\). The finite union over \(\mathcal V\) proves the result.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{eightB}]
Private inertia lines span \(D\), and \(\dim A=R+b_I\). When \(\ker\epsilon=B\) one has \(\dim\epsilon(U)=b_U\) and \(\ker\delta=\rho(B)\). Indeed a lift whose evaluation belongs to \(\epsilon(U)\) can be made to evaluate to zero by division by a unit. Proposition~\ref{exacteight} gives the two identities.

When \(B=0\), \(\delta\) is injective. Here \(\bar A\to D\) is onto and both groups are vector spaces, so a linear section identifies \(B'\) with \(\Gen(L/K)\oplus D\). Lift generators for the cyclic factors of \(C[p^\infty]\) to the \(p\)-part of \(B'\) in Proposition~\ref{exacteight}. Their top nonzero multiples give the independent images of a basis of \(C[p]\). Thus these lifts generate a direct sum with each cyclic length increased by one. The remaining quotient is supplied by a vector space complement in \(\bar A\). Removing a direct summand \(\cyc_p^m\) gives exactly the displayed decomposition. A rational root forces \(B=0\).

Finally the rank differs from \(R\) by a uniformly bounded amount even on the exceptional set, by the exact group formulas. The sum of the \(\lambda_{ic}\) is the sum of the numbers of root orbits by Burnside's lemma. Theorem~\ref{eightA} gives the last assertion with its moment conclusion.
\end{proof}

\begin{corollary}[The quadratic rank family]\label{ell8}
Let \(p=2\) and \(A/K\) be an elliptic curve with model \(y^2=x^3+ax+b\). Use in each block
\[
 G_i(u,v)=v(u^3+auv^2+bv^3).
\]
Then the conclusions of both theorems hold with \(B=0\), with arbitrary local square classes, no torsion growth and rank gain at least \(m\operatorname{rank}_{\Z}\operatorname{End}_K(A)\). If the cubic has \(c\) irreducible factors over \(K\), the coefficient of \(\log\log X\) in the genus rank normalization is \(m(1+c)\).
\end{corollary}
\begin{proof}
The rational root at infinity forces detection. Over every completion take \(x\) sufficiently large in the requested square class, so \(1+a/x^2+b/x^3\) is a square. In Theorem~\ref{eightA} avoid the field generated by torsion points of degree at most \(2^m\) over \(K\), finite by Northcott. Remove the finitely many directions producing torsion, which costs negligible mass by the box argument. Each remaining point is anti-invariant for its generating character. Its endomorphism span has full rank since nonzero endomorphisms are isogenies. These spans are independent by their characters, as in \cite[Theorem G]{iia}. Counting the orbits proves the claim.
\end{proof}

\section{Two different genus groups over the same base}\label{exsect8}
\begin{example}[A class of order four or two]\label{ex8}
Take \(K=\Q(\sqrt{-5})\), \(p=2\), and impose trivial local classes throughout \(S\). The Minkowski bound \(2\sqrt{20}/\pi<3\) gives \(C=\cyc_2\), since the prime above two has square \((2)\) and no integral element has norm two. The unit group is \(\{\pm1\}\), so \(\mathcal V\) is generated by \(-1,2\). Use the same quartic in each block. For the two forms
\[
 G=v(u+v)(u^2-uv+2v^2),\qquad
 G'=(u^2-2v^2)(u^2-8v^2)
\]
the local data are represented, using Corollary~\ref{ell8} for \(G\) and \((1,0)\) for \(G'\). For \(G\) the kernel \(B\) is zero. For \(G'\) all root fields are \(K(\sqrt2)\) so \(B=\langle2\rangle\). In both cases \(b_U=1,\ b_I=0\). With probability tending to one the genus groups are respectively
\[
 \cyc_4\oplus\cyc_2^{R-m-2}
 \qquad\text{and}\qquad
 \cyc_2^{R-m}.
\]
At the same value of \(R\) these formulas have the same order, whereas multiplication by two has different image. The two normalizations use different orbit counts, \(3m\) and \(2m\), respectively. The formulas concern the selected families and do not assert a conditional limit at every fixed \(R\).
\end{example}

For an odd-prime instance take \(p=3\), \(K=\Q(\mu_3)\) and any six distinct rational projective roots with monic affine polynomial of degree six. Trivial local classes are represented at infinity in the parameter line. The base has class number one by the Minkowski bound and \(\dim U=1\). Thus the genus group is \(\cyc_3^{R-m-1}\) with probability tending to one and the normalizing coefficient is \(6m\).

\subsection{Keeping the elliptic curve fixed}
The difference in Example~\ref{ex8} could appear to come from the different numbers of root orbits. The next construction fixes both the number of orbits and the curve on which the rank grows. It uses a coordinate of the usual two-descent map, for which the following direct calculation suffices.

\begin{proposition}[A fixed elliptic curve and a varying kernel]\label{fixedcurve8}
Let \(b\in K\setminus\{0,1,-1\}\) and take
\[
 E_b:\ Y^2=X(X-1)(X-b^2).
\]
Suppose a nonsquare \(c\in K^\times\) represents the square class of the abscissa of a point of \(E_b(K)\) with \(Y\ne0\). Use in every block the quartic
\[
 G_c(u,v)=c(u^2-cv^2)(u^2-b^2cv^2)
\]
and trivial local classes at \(S\). There are families as in Theorem~\ref{eightA} with \(p=2\), with torsion unchanged on \(E_b\), rank gain at least \(m\,\rk_{\Z}\operatorname{End}_K(E_b)\) and
\[
 B=\mathcal V\cap\langle[c]\rangle,\qquad
 \sum_{i,\mathfrak c}\lambda_{i\mathfrak c}=2m.
\]
Here \(\mathfrak c\) ranges over the conjugacy classes of the auxiliary group. In particular the coefficient of the ramification mean and variance is independent of \(c\).
\end{proposition}
\begin{proof}
Put \(z^2=cX\) at the given point. Then \(y=c^2Y/z\) satisfies \(y^2=G_c(z,1)\), giving the required local square class everywhere. Conversely the formulas
\[
 X=z^2/c,\qquad Y=zy/c^2
\]
define a nonconstant map to \(E_b\) intertwining the hyperelliptic involution with negation. Exclude the direction \(v=0\). For \(v\ne0\) a nonzero binary value differs from the affine value by the fourth power \(v^4\). Removing the finitely many torsion directions and avoiding the torsion field of bounded degree as in Corollary~\ref{ell8} proves the rank and torsion assertions. The two quadratic factors are distinct and irreducible, each with root field \(K(\sqrt c)\). The only classes killed by passage to that field are \(1,[c]\), giving the kernel since the local maps on \(S\) vanish. Burnside's lemma gives the last equality.
\end{proof}

\begin{corollary}[Two exact alternatives on one curve]\label{exactpair8}
Over \(K=\Q(\sqrt{-5})\), take \(b=68/21\). There are two selected families for \(E_b\) as in Proposition~\ref{fixedcurve8}, of the same counting order
\(X^{1/2^m}(\log X)^{m-1}\). For all their fields, writing \(r_f\) for the total number of finite ramified primes of \(K\), the groups are
\[
 \begin{array}{c|c|c}
  c&\Gen(L/K)&|\Gen(L/K)|\\ \hline
 2 &\cyc_2^{r_f-m}&2^{r_f-m}\\
 17&\cyc_4\oplus\cyc_2^{r_f-m-2}&2^{r_f-m}.
 \end{array}
\]
In both cases \(r_f\) has a Gaussian limit after centering by \(2m\log\log X\) and dividing by its square root, with convergence of every fixed moment. The rank gain is at least \(m\).
\end{corollary}
\begin{proof}
The required pairs \((z,y)\) are
\((4/3,184/63)\) for \(2\) and \((17,15028/21)\) for \(17\).
They give respectively
\[
 (X,Y)=(8/9,184/189),\qquad(17,884/21).
\]
The class of two generates the nonunit line of \(\mathcal V\) modulo \(U\) by Example~\ref{ex8}. The class of seventeen is not virtual since seventeen is unramified in \(K\) with valuation one at each prime above it. Thus \(B=\langle[2]\rangle\) and \(B=0\), respectively. In both families \(b_U=1,b_I=0\). Theorem~\ref{eightB} gives the alternatives after discarding a set of density zero, since \(\rho(B)\) is all of \(C[2]\) and zero, respectively. The discarding preserves mixed moments by the higher even moments in Theorem~\ref{eightA}.

There is also a construction avoiding this density-zero qualification entirely. Include the following odd places in a common enlarged \(S\). At each rational prime in the table choose one place above it. The primes split in \(K\), are of good reduction for the forms, and the three signs in the table are the quadratic residue symbols.
\[
 \begin{array}{c|rrr}
  \ell&-1&2&17\\\hline
  103&-&+&+\\
  101&+&-&+\\
  41&+&+&-
 \end{array}
\]
For \(c=2\) impose valuation one in the first block at the places over \(103,41\) just selected. For \(c=17\) do so over \(103,101\). Use trivial local classes for every other prescribed entry. A simple root gives the valuation-one conditions by lifting modulo the square of the prime, and we fix the resulting local class. Now \(r_f=R+2\). At the forced primes the sign tests detect exactly the complement of \(\langle[2]\rangle\) for \(c=2\), in the sense of the joint kernel, and have zero joint kernel for \(c=17\). At the other ramified primes for \(c=2\) the class of two is always a square by the factorization. Thus the full kernels are fixed for every field and Proposition~\ref{exacteight} gives the table directly with \(b_I=2\). The same rank argument works for these modified local conditions, and adding two to the count leaves its normalization unchanged.
\end{proof}

These are two formulae in the same variable \(r_f\). No matching of individual fields by discriminant or local Frobenius profile is claimed. The refined Frobenius counts distinguish the two families precisely because they can record which radicals the primes detect.

\subsection{Finite local experiment}
For the first form of Example~\ref{ex8} take \(m=2\) and the auxiliary field \(K(i,\sqrt2,\sqrt{-7})\). The three classes are independent over \(K\), by comparing rational square classes with that of \(-5\). The signs, written as bits with one for negative, are in the order \((-1,2,-7)\). For an unexceptional prime ideal of norm \(q\), let \(f=3+\chi_{-7}\). The probabilities in the joint local sieve for one specified block to be the unique ramified block are
\[
 \pi_v=\frac{f(q-1)}{q(q+1-f)+2f(q-1)}.
\]
Indeed the masses of primitive pairs with no root and with simple valuation one are proportional to \(q+1-f\) and \(f(1-1/q)\). Allow at most one nonzero valuation in the two blocks. The leading term is \(f/q\) as in the prime count proof. The exact probabilities refer to the local sieve before any discriminant constraint.

For the diagnostic below take rational primes \(P>7\) and all primes above them with \(q\le2^{28}\). This fixed numerical convention is independent of any extra exceptional primes one might impose in constructing a global family. The last column gives the sum of \(\pi_v\) within each row, rounded down with absolute error at most \(10^{-8}\).
\begin{center}
\begin{tabular}{crcr}
\toprule
Signs&Prime ideals&\(\lambda_{ic}\)&Local sum\\
\midrule
000&1828228&\(1/2\)&0.68624058\\
001&1828676&\(1/4\)&0.45076209\\
010&1829514&\(1/2\)&0.95833607\\
011&1828480&\(1/4\)&0.45383425\\
100&1828978&\(1/2\)&0.96465622\\
101&1828250&\(1/4\)&0.46707091\\
110&1829060&\(1/2\)&1.00372188\\
111&1828788&\(1/4\)&0.38531226\\
\bottomrule
\end{tabular}
\end{center}
The separate calculation in \texttt{fixed\_curve8.py} checks the two rational points of Corollary~\ref{exactpair8}, the signs and the local lifts. The counts in the table above include both degree-one primes in the split case and the single degree-two prime in the inert case. Inert primes have all three signs positive. Small primes contribute substantial constant terms, so equal densities do not imply equal finite sums.

\section{Proof of cyclotomic descent}\label{descproof9}
\begin{lemma}[The square-divisor tail over the rationals]\label{tail9}
Let \(G\in\Z[u,v]\) be a separable binary form of degree \(r\ge4\), with irreducible factors over \(\Q\) of degrees at most six. Fix primitive congruence conditions with fixed finite value valuations at exceptional primes including all bad primes and those at most \(r+1\). In a fixed bounded region dilated by \(T\ge3\), the number of such pairs giving a nonzero value divisible by \(\ell^2\) for some prime \(\ell>B_0\) is
\[
 O\big(T^2/B_0+T^2/(\log T)^{0.7043}\big)
 \qquad(B_0\ge2).
\]
The implied constant may depend on the form, region and fixed conditions.
\end{lemma}
\begin{proof}
Refine the conditions into finitely many classes modulo \(M\) so that a representative \(v_0\in\Z^2\) has prescribed valuations \(\nu_\ell<v_\ell(M)\) at every \(\ell\mid M\). The lattice \(\Z v_0+M\Z^2\) contains every pair of that class. Let \(D_0\) be a matrix of a basis of this lattice. Every coefficient of \(G(D_0\mathbf x)\) is divisible by \(c=\prod_{\ell\mid M}\ell^{\nu_\ell}\), since modulo \(M\) the polynomial is a power of a linear form times \(G(v_0)\). Hence \(J(\mathbf x)=G(D_0\mathbf x)/c\) is integral. At the exceptional primes the input representing \(v_0\) gives a unit for \(J\). Elsewhere the matrix and scalar are invertible and good reduction with \(\ell>r+1\) supplies a nonroot.

The substitution is invertible over \(\Q\), preserving separability and irreducible factor degrees. Its inverse carries the dilated region into \([-H,H]^2\), with \(H\) a fixed positive multiple of \(T\), chosen at least \(T\). We may take \(B_0\) above every exceptional prime, since bounded \(B_0\) is covered by the trivial estimate. For \(\ell>B_0\) divisibility by \(\ell^2\) is unchanged by removing \(c\).

Put \(P=H^2/(\log H)^{12}\). For primes \(\ell>P\) use the estimate for \(B^*_{J,2}(H)\) in \cite[Section 6, (6.4) and (6.5)]{sx9}. This counts pairs in the full square with a large prime square divisor, regardless of any smaller square divisors. The exponent of \(\log H\) saved there is four for maximum factor degree at most five and \(0.7043\) for maximum degree six. Either gives \(O_J(H^2/(\log H)^{0.7043})\).

For \(B_0<\ell\le P\) put \(D=\lfloor\log H\rfloor\). Nonzero pairs with greatest common divisor above \(D\) cost \(O(H^2/D)\) by summing \(O(H^2/n^2)\) over \(D<n\le H\). Those with a common prime divisor above \(B_0\) cost \(O(H^2/B_0)\) in the same way. Write a remaining pair as \(n\mathbf y\) with \(n\le D\) and \(\mathbf y\) primitive. Then \(\ell\nmid n\), so \(\ell^2\mid J(\mathbf y)\). Simple projective roots lift uniquely modulo \(\ell^2\), giving at most \(r\) lattices of index \(\ell^2\), each defined in one of the two affine charts by a linear congruence.

In one such lattice the number of primitive points of sup norm at most \(H/n\) is
\[
 O\big(1+H^2/(n^2\ell^2)\big).
\]
Indeed a single rational line through the origin contains at most two primitive points. Otherwise two independent points give a parallelogram of diameter \(O(H/n)\) whose translates by their span over \(\Z\) cover the plane. The full lattice therefore has covering radius \(O(H/n)\), and disjoint interiors of its nearest-point cells give the area bound after enlarging the square by that radius. Summing over \(n\le D\) and \(B_0<\ell\le P\) costs \(O_r(DP+H^2/B_0)\). This proves the bound after summing over the fixed residue classes.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{desc9}]
When \(h=1\) the two forms coincide. In all cases the degree of \(H_i^*\) is divisible by \(p\). For \(h>1\) this follows from \(\sum_\sigma\chi(\sigma)^{-1}=0\) in \(\F_p\) by multiplication by a nonidentity element of the character image. The radical class is therefore unchanged by rescaling a parameter pair. Clearing denominators of \(F_i\) by a \(p\)-th power does not change any radical class. Reindexing the product gives
\[
 [\tau H_i^*]=[H_i^*]^{\chi(\tau)}
\]
in the rational function field modulo \(p\)-th powers, for all \(\tau\in\Delta'\). This identity also holds at every admissible \(K\)-pair.

Use Section~\ref{construction} with \(G_i\), placing the bad primes, the primes ramifying in \(E\), and those of the fixed avoidance extension in \(S\). At a good private prime \(v\), the reduced projective root of \(G_i\) belongs to exactly one conjugate factor since the roots are distinct. Frobenius fixes the root and thus preserves the factor. The action on the factors indexed by \(\Delta'\) is regular, whence \(v\) splits completely in \(K'\). At each place above it the valuation of \(H_i^*\) is one of the \(w_\sigma\), nonzero modulo \(p\). This proves independence of the classes over \(K'\), also after adjoining the avoidance extension. Kummer theory gives an elementary extension of degree \(p^m\) over \(K'\).

The eigencharacter identity gives normality over \(K\). Conjugation on the radical Galois group is trivial because the Kummer pairing takes values in \(\mu_p\) and both the target and the radical classes transform by \(\chi\). The quotient \(\Delta'\) is cyclic of order prime to \(p\). A lift of its generator commutes with the kernel and has a unique correction in the kernel making its \(h\)-th power one, since multiplication by \(h\) is invertible there. The resulting abelian group has a unique prime-to-\(p\) complement. Its fixed field is the stated \(L\), and disjointness descends. The same argument on decomposition groups shows the descended local extensions are fixed by the prescribed classes. Equivalently restriction of an elementary character to a local extension of degree prime to \(p\) is injective.

Outside \(S\) the nontrivial inertia lines and their coordinate hyperplanes are as in Lemma~\ref{boxeight}. The unordered lines recover the partition into private supports by grouping primes with identical inertia line, and the ordered norms label the blocks. Equal fields give identical ideals of \(G_i\), even when the valuations of the corresponding \(H_i^*\) differ modulo \(p\). This is why one compares the norm forms. The unit patch and the equal-value surface argument apply unchanged. The only use of the bound on individual factor degrees in the sieve was the single-line large-square tail. In the rational case Lemma~\ref{tail9} supplies it. All shared-prime estimates require only a fixed total degree. Each private prime is tame of index \(p\), so the discriminant cutoff has the same exponent as before. Lemma~\ref{gauseight} and the integration in Section~\ref{distribution} use only the norm forms and fixed local data.

Finally every root field contains \(K'\) since the stabilizer of a root fixes its unique conjugate factor. At the good sampled primes the splitting in \(K'\) permits the same residue test on virtual units. For a class failing the root-field condition choose an element of a root stabilizer moving its radical. Every conjugate still moves the radical, since on the subgroup fixing \(K'\) conjugation rescales this nonzero Kummer evaluation by a nonzero cyclotomic scalar. The class has positive root count and is detected with probability tending to one as in Lemma~\ref{rooteight}. The class field calculation in Proposition~\ref{exacteight} never required \(\mu_p\subset K\), completing the proof.
\end{proof}

\section{Counting by inertia configuration}\label{arrangeproof10}
\subsection{A product calculation with signs}
Assign to each prime outside \(S\) at most one color \(i\), allowed when \(c_v\subseteq\mathcal D_i\). Use finite sets of colored primes. For a configuration \(D\) let \(z_i(D)\) be the product of the norms in color \(i\), and \(N(D)=\prod_i z_i(D)\). Empty colors are allowed temporarily. Give each occurrence of \((i,c)\) real weight \(a_{ic}\), and \(D\) the product weight \(a(D)\). We shall use
\[
 a_{ic}=(p-1)y_{ic}\quad\text{or}\quad -y_{ic},\qquad y_{ic}>0.
\]
The choices of signs are fixed, but the \(y_{ic}\) can tend to one in any way as \(Y\to\infty\). Write \(a^+\) for the all-positive choice, and put \(\beta_i(y)=\sum_c\beta_{ic}y_{ic}\), \(\beta(y)=\sum_i\beta_i(y)\). Use the same forbidden set as in the theorem.

\begin{lemma}[A tilted product sum]\label{tilt10}
For every continuous \(F\) on \([0,1]^t\), write \(\mathbf x_D=(\log z_i(D)/\log Y)_i\). Then
\[
 \frac{\sum_{N(D)\le Y}a(D)F(\mathbf x_D)}
      {Y(\log Y)^{\beta(y)-1}}
 \longrightarrow
 \begin{cases}
 \mathcal C\,\mathbb E F(\mathbf X)/\Gamma(\beta)&
                      \text{for the all-positive choice},\\
 0 &\text{if any allowed weight is negative},
 \end{cases}
\]
where \(\mathbf X\) has the unconditioned Dirichlet law of Theorem~\ref{arrange10}. The same limits with the corresponding indicator hold upon imposing strict increasing order and nonempty colors.
\end{lemma}
\begin{proof}
Write \(T=\log Y\). On the nonnegative orthant consider the locally finite measures
\[
 \mu_Y=T^{-\beta(y)}\sum_D a(D)N(D)^{-1}\delta_{\mathbf x_D}.
\]
For fixed \(s_i>0\) their Laplace transforms are products, with local terms
\(1+\sum_i a_{i,c_v}(\N v)^{-1-s_i/T}\), summing only over allowed colors. All local perturbations have absolute value at most \(1/2\) eventually, by the exclusions. In the logarithm the terms of order at least two thus converge absolutely and uniformly to their values at \(y=1\) and \(1+s_i/T=1\).

For each class \(c\) the prime sum at \(1+z\) equals
\[
 \sum_{c_v=c}(\N v)^{-1-z}
 =\frac{|c|}{|G|}\log(1/z)+c_0(c)+o(1)
 \quad(z\downarrow0).
\]
Indeed the reciprocal prime sum through \(x\) has main term \((|c|/|G|)\log\log x\) and a constant with remainder tending to zero by \cite{mert}. Partial summation against \(x^{-z}\) gives the claim by setting \(u=z\log x\), since \(\int_0^\infty e^{-u}|\log u|\,du<\infty\). This proves existence and positivity of \(\mathcal C\). The positive transform tends to \(\mathcal C\prod_i s_i^{-\beta_i}\), since the full power \(T^{\beta(y)}\) has been divided out. Any negative choice decreases the exponent of \(T\) by an amount bounded below away from zero, including at \(p=2\).

Consequently on compact sets the positive measures converge weakly against continuous compactly supported tests to the measure
\[
 d\mu(\mathbf x)=\mathcal C
       \prod_i\frac{x_i^{\beta_i-1}\,dx_i}{\Gamma(\beta_i)},
\]
and signed measures with a negative choice tend to zero. To see this directly, multiply by \(e^{-\sum_i x_i}\) and push forward by \(x_i\mapsto e^{-x_i}\). The transforms at positive integral vectors give all polynomial moments on the compact cube. Total variation is bounded there by the positive transform at the vector of ones. Polynomial approximation and the gamma integral identify the limits. Pulling back on compact sets proves the assertion. Boundaries of cubes and simplices of positive radius have zero limiting positive mass, so the same argument works with those truncations.

We detail the passage from reciprocal weights to ordinary counting, which requires localization near the boundary. Multiply each weight by \(\log N(D)\). Differentiating the Euler product simultaneously in the norm variables gives the exact convolution with terms indexed by \(v\) and an ordered string of \(j\ge1\) allowed colors at \(v\), of weight
\[
 (-1)^{j-1}\log(\N v)\prod_{b=1}^j a_{i_b,c_v}.
\]
This follows by expanding \(z/(1+z)\) with \(z\) the sum of the local monomials. The remaining configuration \(D'\) is arbitrary. The argument of \(F\) is translated from \(\mathbf x_{D'}\) by \((\log\N v/T)\sum_b\mathbf e_{i_b}\), where \(\mathbf e_i\) is the \(i\)-th coordinate vector. The norm multiplier is \((\N v)^j\). These identities hold coefficient by coefficient with formal prime and color variables, including configurations with a repeated prime which cancel.

The sum of the absolute convolution coefficients for \(j\ge2\), divided by their norm multipliers, converges uniformly by the small-prime exclusions and \(\sum_v\log(\N v)/(\N v)^2<\infty\). Thus their undivided sum up to \(Z\) is \(o(Z)\) uniformly, by separating a fixed finite set of terms from the remaining tail. The prime terms up to \(Z\) are \(O(Z)\) in absolute sum by the prime ideal theorem. For \(N(D')\le Y\) put \(Z=Y/N(D')\). The region \(Z<Y^\delta\) contributes at most a constant times the positive reciprocal mass of \(1-\delta<\sum x_i\le1\), after dividing by \(YT^{\beta(y)}\). This bound tends to zero as \(\delta\downarrow0\).

On \(Z\ge Y^\delta\), a prime of color \(i\) can be taken to translate by \((1-\sum x_j)\mathbf e_i\) up to \(o(1)\) in the normalized sum. Indeed the range \(\N v\le Z/T\) costs \(O(Z/T)\), and in the rest uniform continuity controls the shift by \(\log T/T\). Chebotarev with prime logarithm weights gives coefficient sum \(Z\sum_c a_{ic}|c|/|G|+o(Z)\) uniformly on this range, by partial summation. Passing to the reciprocal measures shows that every signed case contributes zero in the limit. The positive case gives
\[
 \sum_i\beta_i\int_{\sum x_j\le1}
  F\big(\mathbf x+(1-\textstyle\sum x_j)\mathbf e_i\big)\,d\mu(\mathbf x).
\]
Integrate out \(x_i\) first. The factor \(\beta_i\) cancels its denominator, leaving the Dirichlet density multiplied by the resulting \(i\)-th simplex coordinate. These coordinates sum to one. This gives the stated constant, also when \(t=1\).

Finally \(\log N(D)\) may be replaced by \(T\). For \(N(D)\le Y^{1-\delta}\) even the absolute unweighted sum is \(O(Y^{1-\delta}T^{\beta(y)})\) by the reciprocal bound. On the rest the relative discrepancy is at most \(\delta/(1-\delta)\), and the normalized positive logarithm-weighted sum is bounded. Send \(\delta\) to zero. The ordering and nonemptiness restrictions have boundaries of zero Dirichlet probability, and the positive sum dominates all signed sums. This proves the lemma.
\end{proof}

\subsection{Global relations and the limit law}
\begin{proof}[Proof of Theorem~\ref{arrange10}]
The tame discriminant exponent is \(a\) at each ramified prime. Thus the product bound is exactly \(Y\). For fixed nonempty ordered supports let \(E_0\) be the matrix with rows the evaluations of virtual units at these primes, after choosing a generator of each residue unit quotient modulo \(p\)-th powers. For a prime of color \(i\) the inertia column is \(s_v l_i\) for some \(s_v\in\F_p^\times\). Write \(P\) for this matrix. It is onto. The restriction argument of \cite[Lemma 3.1]{ix10} says that the only relation on the columns is \(PE_0=0\). Indeed the quotient of the residue units by the image of the global units maps into the ray class group with quotient \(C\). On passage modulo \(p\) the additional relations are the images of \(C[p]\) under the connecting map, exactly the evaluations of the remaining virtual units. Each permissible matrix has \(p^{r_0\dim C[p]}\) extensions of its inertia coordinate, since two choices differ by a map from \(C/pC\). Fix the unramified projection onto \(C/C_\natural\). The automorphisms preserving it and the ordered lines have order \(p^{r_0(m-r_0)}|J|\). They act freely. The ordering ensures that a field is counted in just one support configuration even if some \(\mathcal D_i\) coincide.

Use additive character orthogonality to count the scalars. The space of relations is \(\operatorname{Hom}(\mathcal V,\F_p^{r_0})\), whose dual is \(\mathcal V^{r_0}\). For a fixed dual tuple \(\boldsymbol\alpha\) the local sum over nonzero scalars is \(p-1\) if \(l_i^{\mathsf T}\boldsymbol\alpha\) evaluates to zero, and \(-1\) otherwise. This test depends only on \(c_v\), since \(v\) splits in \(K'\) and conjugation rescales the evaluation by a nonzero scalar. The local residue test follows by removing the valuation and applying Frobenius to a \(p\)-th root of the unit. The all-positive terms are exactly \(\mathcal H\). Orthogonality contributes \(p^{-r_0\dim\mathcal V}\), giving the claimed constant after Lemma~\ref{tilt10} and the identity \(\dim\mathcal V=\dim U+\dim C[p]\).

For the normal limits put \(L=\log\log Y\) in this paragraph only and take \(y_{ic}=\exp(t_{ic}/\sqrt{\beta_{ic}L})\) for fixed real \(t_{ic}\). The weight marks each occurrence of the corresponding prime type. After dividing by the original count and centering, the logarithmic power in the lemma contributes the factor
\[
 \exp\left(\sum_{i,c}\{\beta_{ic}L(y_{ic}-1)-t_{ic}\sqrt{\beta_{ic}L}\}\right)
 \longrightarrow \exp\left(\tfrac12\sum_{i,c}t_{ic}^2\right).
\]
For a fixed \(w\ge0\) imposing \(\log(Y/\prod_i z_i)\ge w\) replaces \(Y\) by \(Ye^{-w}\), giving the extra factor \(e^{-w}\). The change in the scaled simplex coordinates tends uniformly to zero. Thus the moment generating functions, also tested against continuous simplex functions and these tail events, give the joint independent limit. For clarity, real tilts in a neighborhood of zero bound all moments of the standardized counts uniformly. The unmarked count through \(Z\ge1\) is \(O(Z(\log(2Z))^{\beta-1})\) by the asymptotic. For \(w\le(\log Y)/2\) the resulting tail bound is \(O(e^{-w})\). For \(w>(\log Y)/2\) a factor at most \(O((1+\log Y)^{|\beta-1|})\) is absorbed into \(O(e^{-w/2})\), with empty tail beyond \(\log Y\). These bounds and H\"older give uniform integrability of every fixed mixed monomial.

Every allowed pair occurs with probability tending to one since its mean scale is \(\beta_{ic}\log\log Y\) and its fluctuation scale is the square root thereof. On this event the kernel of \(E_0\) equals \(B\). In the exact sequence for the relative genus group the kernel over \(C_\natural\) is \(\ker P/E_0(U)\), of dimension \(R-r_0-\dim U+\dim(U\cap B)\). Its intersection with the \(p^j\)-multiples is the image of \(W_j\) under the connecting map with kernel \(W_j\cap\rho(B)\), as in \cite[Lemma 3.2]{ix10}. This proves both formulas.
\end{proof}

\begin{corollary}[Root tests of unrestricted degree]\label{roots10}
For each line take an arbitrary separable binary form of positive degree over \(K\), and enlarge \(E\) by the splitting fields. Outside a fixed exceptional set require splitting in \(K'\) and a projective root of the corresponding form modulo the ramified prime. Theorem~\ref{arrange10} applies. Here \(B_i\) consists of the virtual classes becoming \(p\)-th powers in every root field of the form on line \(i\).
\end{corollary}
\begin{proof}
Take all conjugacy classes fixing \(K'\) and at least one root. They include the identity. Away from primes of bad reduction the projective root condition is exactly the fixed-point test. For a root \(\xi\), trivial action of its stabilizer inside \(\Gal(E/K')\) on a radical is equivalent to a \(p\)-th power in \(K'(\xi)\). The latter extension of \(K(\xi)\) has degree prime to \(p\). Taking a norm and using B\'ezout therefore descends the power condition. Intersecting over all roots gives the assertion.
\end{proof}

For instance, over \(\Q\) at \(p=2\), let the two lines be independent. Require a rational linear root on the first, and a root of \(x^2+1\) on the second. Then \((\beta_1,\beta_2)=(1,1/2)\), \(B_1=0\), and \(B_2=\mathcal V=\langle[-1]\rangle\). The limiting proportion on the first line has the beta law of parameters \(1,1/2\) conditioned to lie below \(1/2\). Hence \(P_{\rm ord}=1-1/\sqrt2\). If a third line spanned by the sum is added with the same condition as the first, the equation for that line forces the remaining dual class to vanish. Thus the dependence of the lines affects the constant even though the intersection \(B\) is already zero.

\section{Exact type counts on the iterated logarithm scale}\label{exactproof11}
We need relative precision when increasing order is itself rare. We first separate this question from the scalar and automorphism counts. Here \(R_1\) will refer only to a probability for an initial segment of the lines.

Here and below the number of lines is fixed on the iterated
logarithm scale. The following coordinates record sizes even
when several normalized logarithms tend to zero. Put
\(N_i=\sum_{j\le i}n_j\). For \(1\le i<t\) define
\[
 V_i=\left(\frac{\log\log z_i}{\log\log z_{i+1}}\right)^{N_i}.
\]
Both iterated logarithms are positive by the lower norm
exclusion in \(S\). For a nonnegative vector
\(\boldsymbol\theta=(\theta_i)_{i=1}^t\) write
\(A_i(\boldsymbol\theta)=\sum_{j\le i}\theta_j\). On
\(u\in(0,1)^{t-1}\) define
\[
 \begin{split}
 r_i(\boldsymbol\theta,u)&=
 \begin{cases}
 u_i^{1/A_i(\boldsymbol\theta)},& A_i(\boldsymbol\theta)>0,\\
 0,& A_i(\boldsymbol\theta)=0,
 \end{cases}\qquad 1\le i<t,\\
 w_j(\boldsymbol\theta,u)&=\prod_{i=j}^{t-1}r_i(\boldsymbol\theta,u),
 \qquad D(\boldsymbol\theta,u)=\sum_{j=1}^t w_j(\boldsymbol\theta,u).
 \end{split}
\]
The empty product \(w_t\) is one. Use the point measure on
the empty vector when \(t=1\).

\begin{lemma}[Relative probability of a prescribed order]\label{rare11}
With the hypotheses of Theorem~\ref{exact11}, give each of the \(n\) labeled slots its prescribed prime class. Among tuples of distinct prime ideals with these classes and norm product at most \(Y\), the proportion with \(z_1<\cdots<z_t\) is \((1+o(1))P(\mathbf n)\), uniformly.
\end{lemma}
\begin{proof}
It suffices by subsequence selection to prove the result whenever all the scaled counts have limits. Use \(a_i=n_i/L\to b_i\) on a subsequence, \(a=\sum b_i\) and \(T=\log Y\). Here \(b_i\) denotes a limit, independent of the running maxima used for growing configurations in Theorem~\ref{growing12}. If all limits vanish put \({j_0}=t\). For \(a>0\) let \({j_0}\) be the first block with \(b_{j_0}>0\), and put
\[
 R_1=\prod_{i=2}^{{j_0}-1} n_i/N_i,\qquad
 Q=R_1\,\frac{n_t}{n}\prod_{{j_0}<i<t}(n_i/L)
\]
with \(R_1\) defined in every case and the formula for \(Q\) used when \({j_0}<t\). The slots are labeled throughout. We divide the ordered count by the asymptotic before imposing the order and by \(Q\). This quantity has a positive finite limit even if the ordering is very rare. If \({j_0}=t\) or \(a=0\), set \(Q=\prod_{i=2}^t n_i/N_i\) and use only the last distinguished slot as described below.

\smallskip\noindent\emph{An initial sparse prefix.} Use the independent reciprocal samples of \cite[Lemma 9.1]{ix10}, each slot of color \(c\) having probabilities proportional to \(1/\N v\) through \(Y\) with normalizing sum \(H_c=\delta_c L+M_c+o(1)\). A sample has \(\log\log\N v/L\) within \(O(1/L)\) of a uniform variable on \([0,1]\) in the quantile coupling, by the uniform bound \(\sum_{\N v\le y,\,c_v=c,\ v\notin S}1/\N v=\delta_c\log\log y+O(1)\) for \(2\le y\le Y\). Give every slot its own independent uniform \(U_j\), and use the maximum of these uniforms in each block. Consider the first \(j_0-1\) blocks, with a total of \(s=o(L)\) slots. For an empty prefix put its order probability equal to one. For a nonempty prefix the probability of increasing block sums is relatively asymptotic to the probability that their maxima occur in increasing order, namely the product of \(n_i/N_i\) for these blocks. Indeed the largest uniform belongs to the last block with probability equal to its fraction of slots. Deleting that block leaves a uniform relative permutation of the others, so induction gives the product. To justify relative precision, couple the independent log-log samples to independent uniforms as just described, and write \(S_i^0=\sum_{\text{block }i} e^{L(U_j-1)}\). The actual sums lie between fixed multiples of these. Put \(Z=\prod_{i<j_0}\big(S_i^0/(\sum_{h\le i} S_h^0)\big)\) within that prefix. For the \(i\)-th factor, condition on the sum through block \(i\) and all later blocks. By exchangeability of individual slots through block \(i\), the conditional mean is \(n_i/N_i\), and all later factors are then known. Iterated conditioning therefore gives \(\mathbb E Z=R_1\). Let \(\mathcal M\) be the event that uniform maxima are in increasing order, of probability \(R_1\). Given \(\mathcal M\), the sorted list of uniforms still has its original law, as only the permutation of labels was conditioned. At each selected maximum rank \(r\) the expected sum of exponentials of all lower order statistics relative to it is at most \(s/L\). Indeed condition on the order statistic \(U_{(r)}=u\) and use \((r-1)/(Lu)\), then \(\mathbb E(1/U_{(r)})=s/(r-1)\) for \(r>1\). Consequently every maximum dominates all earlier ranks with high conditional probability. Thus \(Z\to1\) and the actual sums are increasingly ordered with probability \(1-o(1)\) given \(\mathcal M\). Since \(\mathbb E Z=R_1\), one has \(\mathbb E[Z;\mathcal M^c]=o(R_1)\). On actual ordering every factor in \(Z\) is bounded below by a positive constant depending only on the number of blocks and coupling bounds. This proves the relative estimate. Under this conditioning the total prefix sum tends to zero, by comparison with the full sorted sample. For any fixed finite prime set the probability of any prefix visit tends to zero since it is \(O(s/L)\) on \(\mathcal M\). Prefix collisions within or with the remaining reciprocal slots are also negligible. One proof is to sum over all pairs and bound simultaneous uniform coordinates by the intervals for a given prime over the finitely many colors. The union of these intervals has length \(O(1/(L\N v))\), and the sum over all ranks of the sorted uniform sample is permutation invariant. This gives \(O(s(s+n)/L^2)\) after summing squared reciprocal norms on \(\mathcal M\). The exceptional event outside \(\mathcal M\) has already been discarded relatively.

\smallskip\noindent\emph{Distinguished slots after the first positive limiting parameter.} Assume \({j_0}<t\). Discard total norm below \(Y^{1-1/L}\), still negligible relatively since \(Q\gg (1+L)^{-t}\). Write \(S_i\) for the total log norm of block \(i\) divided by \(T\). On the rest insert the identity
\[
 1=\prod_{i>{j_0}}\sum_{v\ \mathrm{in\ block}\ i}
          \frac{\log\N v}{T S_i}.
\]
For the last distinguished slot use the logarithmically weighted prime ideal theorem with budget \(Y^{1-S_0}\) as in \cite[Lemma 9.1]{ix10}, where \(S_0\) is the total normalized logarithm of all slots other than this last one. For \({j_0}<i<t\) the distinguished slot has the finite measure
\(\sum_v(\log\N v)/(T\delta_c\,\N v)\,\delta_{\log\N v/T}\)
on \([0,1]\), tending to Lebesgue measure. Its mass on \([0,x]\) is \(O(x)\) uniformly by the prime bound, including below the first atom. The ordinary reciprocal samples remain in the other slots. The inserted denominators are \(\prod_{i>{j_0}}1/S_i\). On the ordered event \(S_t\ge (1-1/L)/t\), and every intermediate denominator is bounded by the inverse of \(\max(S_{j_0},x_i)\) with \(x_i\) its distinguished coordinate. After integrating those coordinates the bound is \(O((1+\log^+(1/S_{j_0}))^{t})\) by dyadic summation. This is uniformly integrable since
\[
 \Pr(S_{j_0}\le x)\le\big((1+\log x/L)_++O(1/L)\big)^{n_{j_0}}\ll x^{b_{j_0}/2}
 \qquad (0<x<1).
\]
For \(x<(\log 2)/T\) the probability vanishes. Otherwise the bound follows by applying the reciprocal distribution bound to each slot and \(1+y\le e^y\). This bound is independent of the sparse prefix. Thus one may first truncate \(S_{j_0}\ge\eta\), then let \(\eta\downarrow0\). All distinguished collisions are negligible on this truncation by the vanishing maximal atom of each intermediate measure and the ordinary large-prime bound at the last slot. Indeed the total intermediate distinguished mass on a list of \(n=O(L)\) already selected primes is \(O(L/T)\). For the remaining slots use the joint Laplace and collision calculation of \cite[Lemma 9.1]{ix10}. The strip at the last budget boundary has vanishing mass because \(b_{j_0}>0\) supplies a continuous component. The ordinary distinguished prime fills the residual budget on the logarithmic scale and all order boundaries of the positive coordinates have zero limiting mass. These comparisons take place after division by the prefix probability. Indeed the prefix is independent of the later samples before exclusions, and its collision error just established stays negligible under bounded truncated weights. The boundary strip for the last budget is controlled by the continuous law of the first dense block. For the distinguished prime, norms below \(Y^{1-S_0}/T\) have negligible normalized weight, so its normalized logarithm differs from \(1-S_0\) by \(o(1)\) outside a set of vanishing normalized weight.

After summation over slot choices, the prefactor relative to the labeled count before imposing order is \(Q\) times the reciprocal of \(e^{-\gamma a}/\Gamma(1+a)\). This follows from removing one \(H_c\sim\delta_c L\) for each distinguished slot and replacing it by \(\delta_c\) for each intermediate one and by \(\delta_c Y/T\) for the final one. The finite correction for collisions and the terms \(e^{x_cM_c}\) are unchanged by the bounded number of removals. Specifically a residual block of limiting parameter \(b_i>0\) has distribution function \(e^{-\gamma b_i} y^{b_i}/\Gamma(1+b_i)\) on \(0<y<1\) by \cite[Lemma 9.1]{ix10}. For parameter zero the residual mass is at zero. For the first dense block use the derivative of this distribution function on \((0,1)\). For each later block integrate its undistinguished sum up to its final coordinate \(y_i\) and divide by \(y_i\). For the last block its final coordinate is the unused mass after the preceding blocks. The cutoff requires the undistinguished sum in this last block to be below that coordinate. The resulting limit of the ordered fraction divided by \(Q\) is
\[
 \frac{\Gamma(1+a)}{\Gamma(b_{j_0})\prod_{i>{j_0}}\Gamma(1+b_i)}
 \int_{\substack{0<y_{j_0}<\cdots<y_t\\\sum_{i={j_0}}^t y_i=1}}
        \prod_{i={j_0}}^t y_i^{b_i-1}\,dy_{j_0}\cdots dy_{t-1}.
\]
The integral is finite and strictly positive, since each possibly zero parameter occurs after a positive one, and integrating out the later coordinates costs only powers of \(\log(1/y_{j_0})\).

\smallskip\noindent\emph{The last block alone.}
If \(j_0=t\), including when \(a=0\), use just the last
distinguished prime and the same negligible small-product
exclusion. Its denominator \(1/S_t\) is bounded on the ordered
event. Given the ordered prefix, the prefix sum tends to zero.
The remaining last-block mass through one contributes
\(e^{-\gamma b_t}/\Gamma(1+b_t)\), with value one when \(b_t=0\),
by the same reciprocal sampling calculation. Its law has no
atom at one. Thus on the contributing set the last block fills
the budget on the logarithmic scale and \(S_t\to1\) in probability.
Here \(a=b_t\), so the last-block mass cancels the corresponding
factor in the unordered count. The distinguished slot has
\(n_t\) choices out of \(n\), giving the order probability
\((1+o(1))R_1n_t/n=(1+o(1))Q\), also for \(t=1\).

\smallskip\noindent\emph{Comparison to the Dirichlet probability.}
Here is an exact integral that does not involve a singular
simplex density when a parameter tends to zero. For
\(\mathbf a=(a_i)_i=(n_i/L)_i\) we have
\begin{equation}\label{cubeformula19}
 P(\mathbf n)=
  \left(\prod_{i=2}^t\frac{n_i}{N_i}\right)
  \frac{\Gamma(1+n/L)}{\prod_{i=1}^t\Gamma(1+a_i)}
  \int_{(0,1)^{t-1}}D(\mathbf a,u)^{-n/L}\,du .
\end{equation}
Indeed on the ordered simplex put \(r_i=y_i/y_{i+1}\),
so \(y_j=w_j/D\) with \(w_j=\prod_{i=j}^{t-1}r_i\)
and \(D=\sum_j w_j\). The triangular map to \(w_1,\ldots,w_{t-1}\)
has Jacobian \(\prod_{i<t}r_i^{i-1}\), and normalization to
\(y_1,\ldots,y_{t-1}\) contributes \(D^{-t}\) by the rank-one
determinant identity. Thus the unnormalized Dirichlet measure becomes
\[
  D^{-n/L}\prod_{i<t} r_i^{A_i(\mathbf a)-1}\,dr_i .
\]
Use \(u_i=r_i^{A_i(\mathbf a)}\) and
\(\Gamma(1+x)=x\Gamma(x)\) to obtain \eqref{cubeformula19}.
Since \(1\le D\le t\), the integral lies between \(t^{-n/L}\)
and one. Its limit with \(\mathbf a\to\mathbf b=(b_i)_i\)
is \(\int D(\mathbf b,u)^{-a}\,du\) by dominated convergence.

When \(j_0=t\) this limit and the limiting gamma quotient are
both one. Otherwise, writing \(B_i^+=A_i(\mathbf b)\) here,
\[
 \frac{1}{Q}\prod_{i=2}^t\frac{n_i}{N_i}
       \ \longrightarrow\
       \prod_{j_0<i<t}(B_i^+)^{-1},
\]
because \(n_{j_0}/N_{j_0}\to1\). Make the same ratio
substitution on the ordered simplex starting at \(j_0\) in the
preceding distinguished-slot integral. All cumulative parameters
from \(j_0\) onward are positive, so its integral becomes
\[
    \left(\prod_{j_0\le i<t}(B_i^+)^{-1}\right)
            \int_{(0,1)^{t-1}}D(\mathbf b,u)^{-a}\,du .
\]
The unused coordinates \(i<j_0\) integrate to one.
The factor \(1/B_{j_0}^+=1/b_{j_0}\) changes the denominator
\(\Gamma(b_{j_0})\) in the prefactor into
\(\Gamma(1+b_{j_0})\). This is exactly the limit of
\(P(\mathbf n)/Q\). All these limits are strictly positive,
so subsequence selection gives uniform relative precision.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{exact11}]
For slots marked \((i,c)\), take the inertia column \(s_v l_i\) with \(s_v\ne0\) and the evaluation row in \(E_0\) belonging to its prime, as in the proof of Theorem~\ref{arrange10}. The product of the column matrix \(P\) with \(E_0\) must vanish. For \(\boldsymbol\alpha\in\mathcal V^{r_0}\), let \(\sigma_{ic}(\boldsymbol\alpha)\) be \(p-1\) if the radical of \(l_i^{\mathsf T}\boldsymbol\alpha\) is fixed by \(c\), and \(-1\) otherwise. Orthogonality before dividing by any stabilizers gives the scalar count
\[
 H(\mathbf n)=p^{-r_0\dim\mathcal V}
 \sum_{\boldsymbol\alpha\in\mathcal V^{r_0}}
               \prod_{i,c}\sigma_{ic}(\boldsymbol\alpha)^{n_{ic}}.
\]
Indeed the character sum over an individual nonzero scalar is the sum of a trivial additive character over \(\F_p^\times\) or that of a nontrivial character. Conjugacy rescales the evaluation row by a unit, which does not change this alternative. Thus the scalar count is independent of the actual primes in each slot. No cancellation estimate is required even if the resulting integer is small. If it vanishes the field is impossible. Each allowed assignment has \(p^{r_0\dim C[p]}\) extensions of the inertia coordinate. Divide by \(p^{r_0(m-r_0)}|J|\) for the free action preserving the projected data and by \(\prod n_{ic}!\) for the ordering within each pair. Since the products are required to be strictly increasing, there is no further ordering factor.

For the prime tuples apply \cite[Lemma 9.1]{ix10} with prime sets indexed by \(c\), blocks indexed by \(i\), and \(Y'=Y\). The common prime set of two slots in different blocks must be treated as one color in \(\Psi_Y\), since a repeated prime across blocks is forbidden. The hypotheses on the sets follow from Chebotarev and \cite{mert}. Use \(tA\) as the fixed constant for the total number of slots in that lemma. Lemma~\ref{rare11} supplies the factor \(P(\mathbf n)\), even if it tends to zero. When all limiting parameters are positive, the conditional law follows directly from \cite[Lemma 9.1]{ix10}, since strict ordering has positive probability and null boundary. For fixed \(w\ge0\) repeat the count with \(Ye^{-w}\), keeping the array fixed. Only the explicit factor \(Y\) changes by a nonvanishing relative amount, since \(L\) changes by \(O_w(1/\log Y)\), \(n=O(L)\), and all parameters stay in a compact subset of the positive orthant in this limit. The same conditional law for the normalized logarithms therefore gives the joint limit with the independent slack.

For any realization of the array, a virtual unit maps to zero under \(E_0\) precisely when each positive-count class fixes its radical. Apply the exact connecting map calculation in the proof of Theorem~\ref{arrange10} with this kernel. This proves the genus assertion and Theorem~\ref{exact11}.
\end{proof}

\begin{corollary}[Ordered sizes including vanishing parameters]\label{cube19}
Under Theorem~\ref{exact11}, along possible arrays with
\(n_i/L\to b_i\ge0\), put \(\mathbf b=(b_i)_i\) and
\(a=\sum_i b_i\). Select a field uniformly with those counts.
Let \(U^\circ\) have density proportional to
\(D(\mathbf b,u)^{-a}\) on the unit cube. Then
\[
 \left((V_i)_{i<t},\ \left(\frac{\log z_j}{\log Y}\right)_{j\le t},\
                  \log\frac{Y}{\prod_j z_j}\right)
 \Longrightarrow
 \left(U^\circ,\ \left(\frac{w_j(\mathbf b,U^\circ)}
                              {D(\mathbf b,U^\circ)}\right)_{j\le t},\
           \mathcal E\right),
\]
where \(\mathcal E\) is an independent exponential of rate one.
The coordinates \(U_i^\circ\) for which \(A_i(\mathbf b)=0\)
are independent uniforms, independent of the remaining coordinates.
In particular, if \(n=o(L)\), all \(t-1\) ratios have independent
uniform limits although the normalized logarithms concentrate
at the last vertex.
The convergence holds against bounded continuous tests times
\(e^{\tau\Delta}\), where \(\Delta=\log(Y/\prod_j z_j)\)
and \(\tau<1\) is fixed. In particular
\(\mathbb E e^{\tau\Delta}\to(1-\tau)^{-1}\) in this range,
and the expectations diverge for \(\tau\ge1\).
\end{corollary}
When \(b_1>0\), the
positive limiting sizes have density proportional to
\(\prod_j y_j^{b_j-1}\) on the increasing simplex. This density
is integrable even when some later \(b_j\) vanish, because of
the ordering. For example, if \(t=2,\ b_1>0,\ b_2=0\), the
first size has density proportional to
\(y^{b_1-1}/(1-y)\) on \(0<y<1/2\).

\begin{proof}[Proof of Corollary~\ref{cube19}]
The multiplicative factor converting the labeled tuple count
to the field count is constant for the array, by the proof of
Theorem~\ref{exact11}. Thus the average of any function of the ordered line products
over fields equals its average over the labeled prime tuples.
We may work on subsequences where all color proportions on the
scale \(L\) converge, since none enter the claimed limiting law.

Keep \(j_0,T,S_i\) as in Lemma~\ref{rare11}. In that proof one
may insert a bounded continuous test of \(S_{j_0},\ldots,S_t\)
throughout the distinguished-slot calculation. On the truncation
\(S_{j_0}\ge\eta\) the denominators are bounded, the limiting
order and budget boundaries have measure zero, and the estimates
for the omitted terms are multiplied at most by the supremum
of the test. The same uniform integrability removes the
truncation. For \(j_0=t\) one uses directly \(S_t\to1\).
Thus the limit of the sizes from \(j_0\) onward is the
normalized measure in the displayed simplex integral in that
proof, or the point mass at one for the last block alone.
All these sizes are positive almost surely. For \(j_0\le i<t\)
we therefore have
\[
 N_i\log\frac{L+\log S_i}{L+\log S_{i+1}}
    - A_i(\mathbf b)\log(S_i/S_{i+1})
         \longrightarrow 0
          \quad\text{in probability}.
\]
Indeed on sizes bounded below this follows by Taylor expansion
and \(N_i/L\to A_i(\mathbf b)\), and the limiting mass near
zero can be made arbitrarily small. As \(\log\log z_i=L+\log S_i\),
the ratio substitution in Lemma~\ref{rare11} gives the asserted
law in coordinates \(i\ge j_0\).

Suppose \(j_0>1\). For \(i<j_0\) write \(m_i\) for the
maximum of the independent uniforms of block \(i\) in the
coupling in that proof, and set \(m_{j_0}=1\) as an endpoint.
Conditional on \(m_1<\cdots<m_{j_0-1}\), the variables
\[
      (m_i/m_{i+1})^{N_i},\qquad 1\le i<j_0,
\]
are exactly independent uniforms. Indeed the joint density of
the ordered maxima is proportional to \(\prod_{i<j_0}m_i^{n_i-1}\)
on the ordered region. Substitution of the successive ratios
changes this to a product of powers with exponents \(N_i-1\),
by the same triangular Jacobian as before. In particular \(1/m_1\)
is bounded in probability uniformly over the counts, since
\(m_1\) dominates a product of \(j_0-1\) independent uniforms
in this coupling.

We justify retaining this law after the weighted count. The
symmetric difference between actual prefix order and order of
the maxima has probability \(o(R_1)\) under the reciprocal
samples, by the proof of Lemma~\ref{rare11}. On the event of
ordered maxima, each block sum is within fixed multiples of
\(e^{L(m_i-1)}\) with probability tending to one, by the
dominant order statistic estimate there. Thus
\[
      \frac{\log\log z_i}{L}
           = m_i+O(1/L)\qquad(i<j_0)
\]
outside an event of conditional probability tending to zero.
The prefix sum tends to zero and collisions have conditional
probability tending to zero as well. After division by \(R_1\)
the prefix samples are independent of the suffix samples before
the remaining order, collision and budget tests. On the bounded
truncation these tests and weights have the same limit as with
prefix mass zero, since the only new comparison is with a
positive first suffix size and the budget boundary has zero
limiting mass. This argument applies jointly with any bounded
continuous test of the powered maximum ratios, since their law
is fixed and the errors are bounded by the same exceptional
probabilities times the supremum norm. For \(j_0=t\) the
no-atom assertion at one for the residual last block gives
the same conclusion. Removing the truncation as before proves
independence of the maximum ratios from the limiting suffix.

Finally \(\log\log z_{j_0}-L\) is bounded in probability by
positivity of the limiting size. The errors
in replacing \(\log V_i\) by \(N_i\log(m_i/m_{i+1})\) for
\(i<j_0\) thus tend to zero in probability, by \(N_i=o(L)\)
and the bound on \(1/m_1\). This proves the full cube law,
since \(D(\mathbf b,u)\) does not depend on the prefix coordinates.

For any fixed \(s\ge0\), repeat the count and size calculation
with \(Y e^{-s}\) and the same slots, increasing the fixed
bound \(A\) if necessary. The change of \(L\) is \(O_s(1/T)\)
and \(n=O(L)\), so the factor \(L^{n-1}\) changes by a ratio
tending to one. The same is true of \(\Psi_Y\) by uniform
convergence of its log product on compact parameter sets,
and of \(P(\mathbf n)\) by \eqref{cubeformula19}, where the
prefix product is unchanged. The new count divided by the old
one tends to \(e^{-s}\). The \(V_i\) are unchanged as functions
of the products, and the logarithmic normalization changes by
a ratio tending to one. The conditional limit of the sizes
and ratios on every such slack event is therefore the same,
which proves the joint assertion.

This convergence allows exponential weighting of the slack.
In detail, denote the slack by \(\Delta=\log(Y/\prod_j z_j)\).
For \(0\le s\le T/2\), the same comparison of counts gives
\(\Pr(\Delta\ge s)\ll e^{-s}\) uniformly. Indeed the new
iterated logarithm lies in \([L-\log 2,L]\), so the new
power with exponent \(n-1\) is no larger. The remaining
ratios apart from \(e^{-s}\) are bounded on this whole range
by compactness, \eqref{cubeformula19} and the uniform relative
error in Theorem~\ref{exact11}. For \(s>T/2\), bound the
labeled prime tuple count without the order and distinctness
restrictions by
\[
       Ye^{-s}\prod_c H_c^{n_c},
\]
using the reciprocal sums \(H_c\) of Lemma~\ref{rare11}
through \(Y\). Since \(H_c=\delta_c L+O(1)\),
\(n=O(L)\), and \(P(\mathbf n)\gg (1+L)^{1-t}\)
by \eqref{cubeformula19}, division by the initial labeled
count gives \(\Pr(\Delta\ge s)\ll T(1+L)^t e^{-s}\).
Thus for every \(\tau<1\) the variables \(e^{\tau\Delta}\)
are uniformly integrable as \(Y\to\infty\). For \(0<\tau<1\)
this follows by integration of the bounds against
\(\tau e^{\tau s}\,ds\), since
\(T(1+L)^t e^{-(1-\tau)T/2}\to0\). The case \(\tau\le0\)
is immediate. Truncation proves the weighted convergence,
and for \(\tau\ge1\) truncation from below and the infinite
limiting moment imply divergence.
\end{proof}

\subsection{The varying arrangement}\label{growproof12}
In the following argument the use of the auxiliary Galois group is separated from the size of the elementary abelian group being counted.

\begin{proof}[Proof of Theorem~\ref{growing12}]
Give each labeled slot its stipulated conjugacy class. These colors are disjoint in the fixed extension \(E/K\), even when different lines use the same color. Apply \cite[Lemma 9.3]{ix10} to these slots with deletion set \(S\), one ordered block for each line, and norm bound \(Y\). Its estimate uses the prime ideal theorem only for the fixed field \(E\). The proof replaces the large-prime count one coordinate at a time. In a given coordinate only its two neighboring comparisons and the total product bound can change. A box of logarithms of width \(1/(2n)\) below
\[
 \frac{T}{n_i}\left(\rho\,\frac{b_i}{M}+(1-\rho)\frac{2i}{t(t+1)}\right)
\]
in each slot of block \(i\), for \(\limsup MT^{\alpha-1}<\rho<1\), gives a lower bound of order at least \(Y\exp(-O(n\log(2T)))\). This explains why the relative error survives even when the order is very unlikely. Ties among products of discrete norms are excluded literally in \(\mathcal J\).

For every admissible prime tuple the number of scalar choices is exactly \(H(\mathbf n)\) by the character calculation in Theorem~\ref{exact11}. The number of lifts per scalar choice remains \(p^{r_0\dim C[p]}\) since the unramified projection is prescribed. There are \(\prod n_{ic}!\) labelings of the same supports. The order on products forces every change of coordinates between two presentations of the same field to preserve each line individually. Thus the free change-of-coordinates action has order \(p^{r_0(m-r_0)}|J|\), independently of coincidences of class lists. Multiplication and division by these exact positive factors preserve the relative error whenever \(H(\mathbf n)>0\). Otherwise the count is zero. The kernel of the evaluation of virtual units depends precisely on the occurring colors as in Theorem~\ref{exact11}. This proves Theorem~\ref{growing12}.
\end{proof}

\begin{corollary}[Equal rows and a strict order]\label{equal12}
Suppose each row of \((n_{ic})\) is identical. If \(K=\Q\), then \(\mathcal J\) is exactly \(1/t!\) times the same integral without the order restriction. Over an arbitrary base the same identity holds if the discrete slots are restricted to distinct underlying rational primes.
\end{corollary}
\begin{proof}
A tie involving a continuous slot lies in a null set by fixing all other slots. For the remaining comparisons, each discrete block is nonempty and the rational prime divisors of products of different discrete blocks are disjoint by hypothesis. Unique factorization precludes equality. Permuting equal rows preserves the measure and every constraint except order, and permutes the \(t!\) open chambers transitively.
\end{proof}
For unrestricted ideals over a general base, two different primes of residue degree one over the same rational prime can have equal norms, so the same symmetry by itself only divides the mass off the tie set.

\subsection{The field-uniform count}\label{colorproof13}
\begin{proof}[Proof of Theorem~\ref{colors13}]
Use the ordered substitution estimate of \cite[Lemma 9.5]{ix10}
with \(n\) slots and the indicated class for each slot. There
\(Y'=Y\) and the \(b_i,M\) of that estimate agree with ours.
The hypotheses there bound the error before any use of a
character sum. The density of each class on the continuous range
is at least \(\kappa/d_E\) times \(dx/\log x\). This loss must
be included in the lower estimate for the ordered region. It
cannot in general be absorbed into a fixed-field constant.

For every discrete prime assignment counted by this substitution,
the scalar count \(H(\mathbf n)\) is unchanged under individual
row rescalings. Indeed multiplication of that slot's scalar by
the inverse rescales it bijectively back. The lift factor, number
of labelings and quotient by the subgroup \(J\) preserving each line setwise
are the exact factors of Theorem~\ref{growing12} computed at
the current data. If the scalar count is zero, the field count
is zero. Otherwise multiplying the relative inequalities by the
same positive factor proves the result. The genus computation
depends only on the intersection of the kernels, so there is no
analytic error in that computation.

By \cite[(1.4)]{tz13}, \(\log(1/\kappa)\ll B_E\), as detailed
in \cite[proof of Theorem F]{ix10}. For \(B_E\ll T^{1/12}\)
we have \(H_E\gg T^{(\alpha-1/12)/2}\). In the first range
\(M\le n^2\), so \(2\omega<1-\alpha\) and
\(\omega+1/12<(\alpha-1/12)/2\). In the second range these
inequalities hold with \(\omega\) replacing \(2\omega\) in the
first. They give the claimed sufficient conditions.
\end{proof}

\subsection{Transferring an estimate with an exact prefix}\label{manyproof14}
\begin{proof}[Proof of Theorem~\ref{many14}]
The logarithm of one line product is the sum of the logarithms
of the norms assigned to it. Therefore the first lines with
sum at most \(n_*U_0\) constitute a uniquely defined prefix
of each ordered tuple. In any later line at least one slot
has logarithm above \(U_0\), since the line has at most \(n_*\)
slots. These are exactly the rules in \cite[Theorem G]{ix10}
for \(N=n,\ m_i=n_i,\ \mathcal D=S,\ Y'=Y\). In particular
equality at the threshold is treated discretely. Equal norms
from distinct ideals do not count as a repeated ideal.
The relative bound there applies to all labeled slots
before we divide by any permutation factors. It keeps the
exceptional zero in the logarithmic measure.

The number of choices of scalars is \(H(\mathbf n)\) for
each tuple by the rescaling argument in the proof of
Theorem~\ref{colors13}. The prime identities in the prefix
do not affect that argument. The lift factor is still
\(p^{r_0\dim C[p]}\), and the same free action and slot
labelings as in Theorem~\ref{growing12} divide by
\(p^{r_0(m-r_0)}|J|\prod_{i,c}n_{ic}!\). Hence we get the
stated formula, including exact zero when the scalar equations
have no solution. All kernel intersections defining the genus
quotient depend only on the occupied types.

For the two power ranges use \(t n_*\le n^2\) and \(t n_*\ll n\),
respectively. In the first case choose \(\xi<\alpha<1-2\omega\),
in the second choose \(\xi<\alpha<1-\omega\), and put \(U_0=T^\alpha\).
Then \(H_*\gg T^{(\alpha-\xi)/2}\) and \(t n_*U_0=o(T)\).
These conditions imply the required inequalities, and
\(n_* U_0=o(T)\) proves the assertion on list size.
\end{proof}

\subsection{Transfer at the boundary}\label{linesproof15}
\begin{proof}[Proof of Theorem~\ref{lines15}]
Apply \cite[Theorem H]{ix10} with
\(m_i=n_i,\ N=n,\ \mathcal D=S,\ Y'=Y\) before identifying
any slot permutations. Its frozen and exact completion terms
are exactly those of \(\mathcal J_\dagger\). In particular the
comparison is uniform in the identities of all frozen primes.
The quotient giving the count multiplies the labeled answer by
\[
 \frac{H(\mathbf n)p^{r_0\dim C[p]}}
 {p^{r_0(m-r_0)}|J|\prod_{i,c} n_{ic}!}
\]
as in the proof of Theorem~\ref{many14}. The rescaling only uses
the type of each slot, which is unchanged by exact completion.
This nonnegative factor preserves the estimate and gives exact
zero when the scalar count vanishes. Multiplication takes place
after summing all frozen choices, so an individual choice need
not be invariant under a slot permutation.

Take \(U_0=T^\alpha\) with \(\xi<\alpha<1-\omega\). Since
\(d_E\ll B_E\), the exponent \(H_*\) is at least a constant
times \(T^{(\alpha-\xi)/2}\). The deletion and error conditions
follow. In several lines the log of the required norm cutoff is
at most \(n_*U_0+1=o(T)\) regardless of the number of lines.
For one line take any \(\xi<\alpha<1\) and use \(U_0+1=o(T)\).
This proves the length assertion without estimating the cost
of enumerating assignments of distinct primes from that list.
\end{proof}

\section{From local weights to simultaneous values}\label{markproof16}

We prove Theorem~\ref{marks16}. The patch exists by the same
argument as for Lemma~\ref{boxeight}. The linear automorphism
group is finite since it permutes at least three distinct
projective zeros with finite scalar kernel. Its nonidentity
fixed sets have empty interior on the normalized hypersurface,
which is smooth by homogeneity. Shrinking the patch around a
generic point separates all its translates and puts the
ratios of the embedded values in a neighborhood of one
containing no other unit, by discreteness of the integral
lattice. The boundary of the bounded cone is covered by
finitely many Lipschitz images of bounded sets of dimension
\(2d-1\), using the radial parametrization also at the vertex.

The following proof retains the degree in the equal-value
estimate and the content of a pair in the squarefree sieve.
The constants in this section may depend on the fixed forms,
field, congruence and patch. All occurrences of \(\epsilon>0\)
allow arbitrarily small fixed losses. We use
\(\#\{\mathfrak a:\N\mathfrak a\le H\}\ll_K H\)
for nonzero integral ideals. For example, multiply each ideal
by a fixed representative of its inverse class and balance a
generator by units. Dirichlet's unit theorem makes its embeddings
\(O_K(H^{1/d})\), leaving \(O_K(H)\) lattice points.
The divisor bound and \(C^{\omega(\mathfrak a)}
\ll_{K,C,\epsilon}(\N\mathfrak a)^\epsilon\) for fixed \(C\)
follow by bounding each local exponent factor by a small power
of the norm, with a constant at the finitely many small primes.
Here \(\omega\) counts distinct prime ideals.

\begin{lemma}[Quintic directions over the base field]\label{five18}
Let \(Q\) be a fixed integral separable binary quintic over the
number field \(K\), of degree \(d\) over \(\Q\). For an integral
pair \(x\) of content \(\mathfrak b\), meaning the ideal spanned
by the coordinates, assume \(|\N_{K/\Q} Q(x)|\ll
(A\,\N\mathfrak b)^5\), with \(A\ge1\) and \(Q(x)\ne0\).
The number of projective directions with
\((Q(x))\mathfrak b^{-5}\) divisible by the square of some
prime of norm \(>Z\ge1\) is
\[
                    \ll_{\epsilon,Q,K} A^{5+\epsilon}/Z^2 .
\]
The implied constant also depends on the fixed norm bound.
\end{lemma}
\begin{proof}
The normalized ideal is integral by homogeneity and invariant
under changing representatives. Its odd support, the squarefree
ideal \(\mathfrak a\) formed from primes of odd valuation, has
norm \(\ll A^5/Z^2\). Indeed removing a prime square leaves
all parities unchanged. We bound the number of directions for
each such ideal by \(C^{1+\omega(\mathfrak a)}\), where
\(\omega\) counts distinct prime divisors.

Factor \(Q\) over a fixed finite extension \(L/K\) into five
linear factors \(\ell_i\), and take the smooth projective
curve \(C_Q\) obtained from \(\mathbf P^1\) by adjoining
\(\sqrt{\ell_i/\ell_1}\), \(2\le i\le5\). Zeros at the four
distinct numerator roots give independence over the algebraic
closure of constants. The cover is geometrically connected of
degree sixteen. Each of the five roots has inertia order two,
including the denominator root, since over algebraically closed
residue fields the local square class depends only on valuation.
There is no further branch point. Riemann--Hurwitz gives
\(2g-2=16(-2+5/2)=8\), so \(g=5\).

Enlarge \(L\) once to make the two-torsion of the Jacobian \(J\)
rational. Let \(T\) contain all infinite places, primes above
two, primes of bad reduction of \(J\), primes where the integral
linear factors fail to have distinct primitive reductions, any
fixed denominators and coefficient primes, and the primes over
\(\mathfrak a\). Its size is \(O(1+\omega(\mathfrak a))\).
Away from \(T\), divide \(x\) locally by a generator of the
extended content. At most one factor of the resulting primitive
pair can be a nonunit. Its valuation is even by the normalized
ideal condition. Thus all four ratios have even valuation there.
Every direction lifts to \(C_Q(M)\) in a multiquadratic extension
\(M/L\) of degree at most sixteen unramified outside \(T\).

For completeness, the maximal pro-two extension of \(L\)
unramified outside \(T\) has Galois group generated
topologically by \(h=O(1+|T|)\) elements. Its quadratic
characters come by Kummer theory from elements of even valuation
outside \(T\). Their dimension is bounded by the dimension of
units modulo squares, the two-rank of the class group and the
number of allowed finite valuations, by recording parities
and taking ideal square roots in the kernel. Choose elements
dual to a basis of these characters. A proper closed subgroup
they generated would remain proper in some finite two-group
quotient, hence be killed by a nontrivial quadratic character,
a contradiction. There are at most \( (16!)^h\) choices of
\(M\), by the action on cosets and the stabilizer of the first
coset. Each corresponding subgroup is generated by at most
\(16(h+1)\) elements by Schreier rewriting on the cosets.
Every quadratic extension of \(M\) unramified outside places
over \(T\) lies in the same pro-two extension since its normal
closure over \(L\) is obtained by composing quadratic extensions
over \(M\). Thus there are at most \(16(h+1)\) independent
quadratic characters of \(M\) with these restrictions.

The injection \(J(M)/2J(M)\hookrightarrow H^1(M,J[2])\)
has image unramified away from \(T\). At good odd primes a
point extends by properness and its halves form a finite
\'etale scheme over the valuation ring. Since \(J[2]\) is
constant, the preceding character estimate bounds the rank
by \(2g\cdot16(h+1)\). Theorem 1.1 of Dimitrov, Gao and
Habegger \cite{dgh18} bounds the number of points on the
curve by a fixed constant to the power one plus this rank
because the genus and absolute field degrees are bounded.
Summing over \(M\) proves the asserted bound per ideal.
Finally \(C^{\omega(\mathfrak a)}\ll_\epsilon
(\N\mathfrak a)^\epsilon\) by absorbing the finitely many
small primes. Ideal counting and adjusting \(\epsilon\)
finish the proof.
\end{proof}

\begin{lemma}[Truncating the square divisors]\label{tail16}
Put \(D=B^{d/2}\). The number of integral \(x\in B\Omega\)
for which some squarefree ideal \(\mathfrak c\) outside \(S\)
has \(\N\mathfrak c>D\) and \(\mathfrak c^2\mid(F(x))\)
is \(O_\epsilon(B^{d(2-\lambda_F)+\epsilon})\).
\end{lemma}
\begin{proof}
The ideal \(\mathfrak b\) generated by the two coordinates of
\(x\) is its content. Write \(H=\N\mathfrak b\).
We have \(H\ll B^d\) from either nonzero coordinate. The
lattice of an ideal of norm \(H\) has minimum distance
\(\gg H^{1/d}\) by the norm bound on a nonzero difference.
Thus at most \(O(B^{2d}/H^2)\) pairs have this content.
Summing for \(H>D\) gives \(O(B^{2d}/D)\).

Fix a content of norm \(H\le D\). Each projective direction
has at most one representative with this content in the cone.
Indeed the representatives differ by a unit, have equal radial
parameter and after normalization have equal \(F\)-values,
so this unit acts by an automorphism excluded by the patch
unless it is one. Their relative projective height, the product
of the archimedean coordinate maxima with complex places counted
twice, divided by \(H\), is \(O(B^d/H)\). Put \(A=B^d/H\).

Remove from \(\mathfrak c\) the primes dividing \(\mathfrak b\).
The remaining part has norm \(>D/H\). At a remaining prime
the pair is primitive and a square divisor forces one of at most
\(r\) projective classes modulo the prime square by simple lifting.
Thus for a fixed squarefree divisor \(\mathfrak e\) of this part,
of norm \(M\), the number of directions is
\[
 \ll_\epsilon M^\epsilon(1+A^2/M^2).
\]
This is the determinant estimate of \cite{iib} with whole archimedean lines.
Indeed for two directions in the same classes the product of
the finite normalized determinant ratios is at most \(M^{-2}\).
The product formula gives a lower bound \(\gg A^{-2}\) on the
product over all places for distinct directions. Partition one
archimedean projective line, using its two bounded charts, into
\(O(k)\) cells of diameter \(O(k^{-1/n_w})\), where \(n_w=1,2\)
at a real or complex place. The product of the archimedean
ratios in one cell is \(O(1/k)\). Taking
\(k> C_K A^2/M^2\) with a sufficiently large constant and
rounding up proves the bound for each choice of residue classes.

If all remaining prime norms are at most \(D\), multiply them
until first passing \(D/H\). This gives a divisor with
\(D/H<M\le D^2/H\). Summing the preceding estimate over
all ideals in this interval costs
\[
 \ll_\epsilon B^\epsilon
 \left(\frac{D^2}{H}+\frac{B^{2d}}{HD}\right).
\]
The same bound for the reciprocal-square contribution applies
to any prime norm \(q>D\). For \(D<q\le A^{4/3}\) the constant
term in the estimate costs at most
\(O_\epsilon(B^\epsilon A^{4/3})\).

For \(q>\max(D,A^{4/3})\) a single irreducible factor of
\(F\) is divisible by the prime square. For a quintic factor
continue the constant-term estimate up to \(q\le A^{5/3}\),
at cost \(O_\epsilon(B^\epsilon A^{5/3})\). Above that
threshold apply Lemma~\ref{five18} with \(Z=A^{5/3}\), since
the norm of a quintic value is \(O(B^{5d})\), for the same
cost. Fixed denominators do not affect primes of norm \(>D\)
for large \(B\).

For any remaining factor, of degree at most four, complete it
to a fixed integral separable quartic \(Q\) by adjoining
distinct linear factors if necessary, clearing fixed denominators
away from the good primes. The finitely many zero directions of
the additional factors cost \(O(1)\) for this content.
For the other directions the integral ideal
\((Q(x))\mathfrak b^{-4}\) has norm \(O(A^4)\) and contains
the prime square as a divisor. Consequently the product \(D_2\)
of norms of primes of odd valuation in \(Q(x)\) is
\(\ll A^4/q^2\ll A^{4/3}\). This uses that the removed content
has exponent four.

We recall the precise direction bound used here. For a fixed
square class of quartic value with odd support of size \(s_2\)
and product \(D_2\), one can bound the number
of directions up to this height by
\[
 C\left(1+C\sqrt{\frac{\log(2B)}{\log(2D_2)}}\right)^{C(1+s_2)} .
\]
Here is a proof. Work over a fixed splitting field \(L\) of
the quartic. Its smooth double cover of the projective line
has genus one by Riemann--Hurwitz, and taking a branch point
as origin makes the involution negation. Call this curve \(E_Q\).
For the fixed square class, adjoining a square root of its
representative gives an extension \(M/L\) of degree at most
two. Rational directions lift to the subgroup on which Galois
acts via the corresponding sign character. The rank is
\(O(1+s_2)\) by the character and good-reduction argument in
Lemma~\ref{five18}, using the rational branch points to obtain
rational two-torsion. Torsion is uniformly bounded by Northcott
over fields of bounded degree.

The canonical heights of the lifts are \(O(\log(2B))\), since
twice canonical height differs from the logarithmic projection
height by a bounded amount on this fixed curve. A nontorsion
point of the same subgroup projects to an \(L\)-rational
direction with the prescribed square class over \(L\).
At every prime of odd valuation outside the fixed ramification
set, the parity stays odd in \(L\), even after removing the
fourth power of the coordinate content. Thus the norm of the
normalized quartic ideal over \(L\) is at least a fixed multiple
of \(D_2\), and is bounded above by a constant times the fourth
power of the relative projective height over \(L\). This gives
canonical height \(\gg\log(2D_2)\) for large \(D_2\), with
bounded \(D_2\) covered by Northcott's positive minimum for
nontorsion points of bounded degree. In the Euclidean space of
the subgroup modulo torsion with squared norm given by canonical
height, balls of half the minimum distance around these lifts
have disjoint interiors. Comparing volumes inside the ball of
the original radius enlarged by that half distance gives the
displayed estimate after multiplying by the torsion bound.
Changing the height by a fixed power changes only \(C\).
This is \(B^{o(1)}\) uniformly. Indeed for \(z=\log(2D_2)\)
we have \(s_2\ll1+z/\log(2+z)\), by ordering prime norms.
If \(z\le\sqrt{\log(2B)}\) take the logarithm and use
\(O(\sqrt{\log(2B)}\log\log(3B))\). Otherwise use
\(\log(2+z)\gg\log\log(3B)\) and
\(z\log(2+\log(2B)/z)\ll\log(2B)\).
For each odd support only boundedly many square classes occur,
since their ratios have all valuations even and the units
modulo squares and the class group are finite.
There are \(O(A^{4/3})\) possible supports by ideal counting.
This last argument counts the union over the large primes
without summing over \(q\).

Finally sum over \(\mathfrak b\) using
\(\sum_{H\le D}1/H\ll\log(2D)\) and
\(\sum_{\mathfrak b} H^{-4/3}<\infty\), with ideals counted
with their multiplicities in these sums. The total is
\[
 \ll_\epsilon B^\epsilon(D^2+B^{2d}/D+B^{d(2-\lambda_F)}),
\]
after adjusting \(\epsilon\). This proves the lemma.
\end{proof}

\begin{lemma}[Uniform count before passage to fields]\label{local16}
Fix one tuple as in Theorem~\ref{marks16}, with \(P\le B^{d/2}\).
Before identifying fields, the number of allowed pairs is
\[
 \Delta_F B^{2d}w(\mathbf v)+
 O_\epsilon\left(B^\epsilon
       (B^{d(2-\lambda_F)}+B^{2d-1}P^{-1+1/d})\right).
\]
If a marked weight is zero, no such pair exists.
\end{lemma}
\begin{proof}
For the moment omit the condition of having a prime outside
\(S\) for each block. Its failure costs \(O(1)\) pairs. Indeed
a missing prime fixes the absolute norm of the corresponding
value by the exceptional valuations. The norm of that form is
bounded away from zero on the compact normalized patch, giving
a bounded radial parameter.

At a good prime of norm \(q\), the nonprimitive pairs contribute
\(q^{-2}\) to the bad density. Each projective root has
\(q-1\) primitive representatives modulo the prime. Exactly
one out of \(q\) lifts in the transverse coordinate has order
at least two, by the simple root condition. This gives the
accepted density \(\delta(c,q)\) and the density
\(h_i(c)(q-1)^2/q^3\) of a mark in block \(i\).
For a mark we require primitivity explicitly in this local
calculation. It is automatic for the final squarefree product
since \(r\ge4\), even when \(r_i=1\).
Distinct factors have no common reduced projective zero.
The densities of acceptance are positive and differ from one
by \(O_r(q^{-2})\), proving positivity of \(\Delta_F\).

We give the lattice estimate for the uniformity in the tuple.
Expand the squarefree condition at the unmarked good primes by
the ideal M\"obius function and keep squarefree ideals
\(\mathfrak c\) with \(M=\N\mathfrak c\le D=B^{d/2}\).
By Lemma~\ref{tail16} the discarded terms contribute
\(O_\epsilon(B^{d(2-\lambda_F)+\epsilon})\), using the divisor bound on
the nonzero value ideal of norm \(O(B^{dr})\).

For a primitive vector near a root choose the corresponding
linear congruence in one of the two charts, using its unique
lift modulo the prime square. Write \(R_j\) for its full
linear lattice at depth \(j=1,2\), and \(O_v\) for the
lattice of pairs both zero modulo \(v\). For one marked root
the indicator for primitivity and order one is
\[
 {\bf1}_{R_1}-{\bf1}_{O_v}-{\bf1}_{R_2}
                  +{\bf1}_{R_2\cap O_v}.
\]
Sum this over roots of \(G_i\). At \(v\mid\mathfrak c\) the
indicator of order at least two in \(F\) is
\({\bf1}_{O_v}+\sum({\bf1}_{R_2}-{\bf1}_{R_2\cap O_v})\),
summing over all roots. The local indices of \(R_1,R_2,O_v\)
and \(R_2\cap O_v\) are respectively \(q,q^2,q^2,q^3\).
In particular there are \(O_\epsilon(B^\epsilon)\) signed
lattice terms for this ideal and tuple. By the Chinese remainder
theorem every term including the fixed congruence is a translate
of an \(\mathcal O_K\)-lattice of index \(J_0\ge PM^2\)
in \(\mathcal O_K^2\). Before translation it
contains a coordinate lattice \(\mathfrak l\times\mathfrak l\)
with \(\N\mathfrak l\le J_0\). Take the product of the moduli
at the maximal depths used, including \(\mathfrak m\).

For clarity, the error from replacing a translated lattice
count by its volume term is
\[
 \ll B^d+B^{2d-1}J_0^{-1+1/d}.
\]
If \(J_0\le B^d\), the covering radius is \(O_K(J_0^{1/d})\).
Indeed Minkowski gives a nonzero element of \(\mathfrak l\)
of this size and its multiples by an integral basis span a
sublattice of bounded cell diameter on this scale. The boundary
neighborhood of this width in \(B\Omega\) has volume
\(O(B^{2d-1}J_0^{1/d})\), by covering the finitely many
Lipschitz charts by cubes of that width. Use nearest-point
cells of volume \(J_0\operatorname{covol}(\mathcal O_K^2)\).
If \(J_0>B^d\), the volume term is \(O(B^d)\). If two
differences of points are independent over \(K\), multiplying
both by the same integral basis bounds the covering radius
by \(O(B)\). The disjoint cells give \(O(B^{2d}/J_0)\)
points. Otherwise all points lie in one affine \(K\)-line
or a singleton. A nonconstant coordinate on the line is
injective and has \(O(B^d)\) integral choices. This proves
the estimate also for lattices of large index.

Summing the errors gives
\[
 \ll_\epsilon B^\epsilon\left(
 B^dD+B^{2d-1}P^{-1+1/d}
 \sum_{\N\mathfrak c\le D}(\N\mathfrak c)^{-2+2/d}\right).
\]
For \(d=1\) the second term is \(O(BD)\) inside the parentheses.
For \(d\ge2\) the sum is \(O(\log(2D))\).
The volume terms give precisely the local fractions above,
including the factor \((\N\mathfrak m)^{-2}\).
Extending their M\"obius sum to all ideals costs
\(O_\epsilon(B^{2d}D^{-1+\epsilon})\) since the factors of
the bad density are \(O_r(q^{-2})\). At each mark the local
fraction replaces the ordinary acceptance density, giving
the stated weights.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{marks16}]
A prime dividing a value outside \(S\) has order one in
exactly one form. Such a prime in each block detects its
generator by the valuation modulo \(p\). Thus the classes
are independent and Kummer theory gives degree \(p^m\).
At a marked or other dividing prime the ramification index
is \(p\), because the remaining unit radicals give unramified
extensions there and the valuation-one radical is totally
ramified. No other prime outside \(S\) ramifies. The discriminant
tower formula therefore gives
\[
 |\Disc L_x|=C_F|\N F(x)|^a.
\]
Since the radial parameter of \(x\) is \(|\N F(x)|^{1/(dr)}\),
this proves the precise cutoff assertion.

For a fixed tuple, two representations of the same field have
the same set of ramified primes outside \(S\), even for the
empty tuple. Hence their squarefree product ideals outside \(S\)
agree. At \(S\) the valuations agree by construction. The
ratio of the two values of \(F\) is a unit, so the radial
parameters coincide and the patch forces equality of the values.
This argument needs no preferred ordering of an unmarked
Kummer basis.

Here we keep the degree in the proof of
\cite{iib}. For relative height \(\le Z\), \(Z\ge2\),
the surface \(F(x)=F(x')\) has
\[
 O_{K,F}(Z^{1+\theta_r}\log^{12}(2Z)),
 \qquad \theta_r=3/(2\sqrt r),
\]
rational points off its geometric lines. Indeed both binary
gradients vanish simultaneously only at the affine origin.
The projective surface is smooth and geometrically integral,
since two geometric components would intersect. The auxiliary
polynomial of \cite[Theorem 5.2]{ps} with no prescribed reductions
has degree \(O_{K,F}(Z^{\theta_r}+\log(2Z))\) and does not
contain the surface. The distinct curve degrees \(e_j\) in
the intersection sum to \(O(Z^{\theta_r})\) by B\'ezout.
Components not defined over \(K\) contribute only intersections
with conjugates, costing \(O(Z^{2\theta_r})\).
For the other components of degree at least two apply
\cite[Theorem 1]{bck} with absolute height \(Z^{1/d}\).
The resulting bound per component is
\(O_K(e_j^2 Z^{2/e_j}\log^{12}(2Z))\).
Before the logarithms, degrees two through seven cost in total
at most a constant times \(Z\sum e_j\), and larger degrees
cost \(O(Z^{1/4}(\sum e_j)^2)\). Since \(\theta_r\le3/4\)
these bounds give the asserted estimate.

The geometric lines with nonzero values are graphs of linear
automorphisms, by the projection argument of
Lemma~\ref{boxeight}. More explicitly a rank-two projection
on one side forces rank two on the other by separability.
If both have rank at most one, the nonzero binary restrictions
would be powers of independent linear coordinates, precluding
equality. A geometric graph not defined over \(K\) has at most
one rational point by conjugation. The other graphs give only
identical pairs by the patch condition. Every projective point
of an accepted collision has boundedly many lifts, since the
pairs are primitive everywhere and unit multiples in the patch
have equal radial parameter and equal value. As \(Z\ll B^d\)
for these points, the loss in passing to distinct fields per
tuple is \(O_\epsilon(B^{d(1+\theta_r)+\epsilon})\).
Here all nonidentity graphs can be removed simultaneously since
the geometric automorphism group is finite.

At every positive slot the weight is at least
\(q^{-1}(1-1/q)^2\). As the ideals are distinct,
\(w(\mathbf v)\gg_\epsilon P^{-1-\epsilon}\)
by absorbing the finitely many small primes into a constant.
Combining Lemma~\ref{local16} and the collision estimate, the
relative error for a positive main term is therefore
\[
 O_\epsilon\!\left(B^\epsilon
     (P B^{-d b_r}+ B^{-1}P^{1/d})\right)
\]
with arbitrarily small losses. The range in the statement
gives \(O_\eta(B^{-\nu})\). A slot with zero weight has
no primitive root and cannot occur.

Sum this estimate over labeled tuples. Positivity retains its
relative error. For the remaining weighted prime sum use
\cite[Theorem I]{ix10} with the fixed field \(E/K\), exclusions
\(S\), the indicated colors and the block sizes of this theorem.
Indeed for \(q=e^y\) above the cutoff and \(h_i(c)>0\),
\[
 \log w_i(c,e^y)=\log h_i(c)-y+
 2\log(1-e^{-y})-\log\delta(c,e^y).
\]
Its derivative is bounded in absolute value by a fixed constant
for all large \(U_0\) and \(y\ge U_0\), since the denominator
tends uniformly to one and its derivative is \(O_r(e^{-2y})\).
Hence the logarithm of the product satisfies the required
variation bound in the sum of coordinate distances, independently
of the number of slots. Zero types are discarded before this
step. The fixed deletion bound holds eventually. The exceptional
factor of the prime density, when present, is retained in
\(\mathcal M_F\). This proves the second estimate, including
exact zero. Restriction to a discrete event just sets unwanted
coefficients to zero, so both comparisons are uniform under
the restriction. Dividing by the corresponding positive total
also gives the same order of error in total variation for
conditional distributions of the discrete choices.
\end{proof}

\paragraph{Convex restrictions on marked primes.}
The incidence estimate extends to a further convex Borel
restriction of each free logarithmic domain. Write \(D_*\) for
the resulting domain and assume each nonempty one contains a
closed cube of radius \(\sigma_*\) for the maximum norm. One may
also multiply the prime weight on each such domain by a bounded
nonnegative Borel function \(g\) with
\[
 g((1-t)y+tz)\ge(1-t)^h g(y)
 \quad (y,z\in D_*,\ 0<t<1,\ h\ge0).
\]
Assume \(\log(2+h+1/\sigma_*)=o(H_*)\) uniformly. Apply the
same cuts and weights in exact completions and in the integrals.
Indeed the individual field error is uniform and positivity
preserves it on summation. The slot weights satisfy the logarithmic
variation bound just proved. Theorem J of \cite{ix10} now
applies term by term. Its contraction toward a cube center
moves each boundary cell inside the domain while losing only an
exponentially small fraction of the integral. Thus the same
incidence comparison holds, with possibly a smaller absolute
exponent in the exponential error. For example a supplementary
interval for the log norm of every free mark and a lower bound
on the sum of these logarithms are permitted whenever their
intersection with the original constraints contains such a cube.

\begin{corollary}[Sixteenfold fields from four linear factors]\label{linear16}
Let \(p=2\), \(K=\Q\), and take
\[
 (G_1,G_2,G_3,G_4)=(u,v,u-v,u+v),\qquad
 (u,v)\equiv(2,1)\pmod {720}.
\]
Take \(E=\Q\), \(S=\{2,3,5\}\), and choose the normalized patch
in \(u>v>0\). Let \(R_x\) be the number of distinct primes
outside \(S\) dividing \(F(x)\). Throughout the family of
Theorem~\ref{marks16},
\[
 \Gen(L_x/\Q)\simeq\cyc_2^{\,R_x-2},\qquad
 |\Disc L_x|=2^{24}|F(x)|^8 .
\]
After omission of finitely many fields the elliptic curve
\(A:y^2=x^3-x\) gains rank already in
\(\Q(\sqrt{F(u,v)})\subset L_{(u,v)}\). The count of these
degree-sixteen fields up to discriminant \(X\) is
\[
 \Delta_F (X/2^{24})^{1/16}
 \left(1+O_\epsilon(X^{-1/128+\epsilon})\right).
\]
For any fixed \(0<\tau<1/128\) the marked estimates of
Theorem~\ref{marks16} apply through \(Y\le X^{1/128-\tau}\)
for all sufficiently large \(X\).
\end{corollary}
\begin{proof}
The residues are primitive and \(720=16\cdot9\cdot5\).
At two the four square classes are those of \(2,1,1,3\),
since the unit parts agree modulo eight. At three they are
again those of \(2,1,1,3\), using unit parts modulo three.
At five all four are units. At each of two and three the
valuation of the product is one. The four private primes
give degree sixteen. At two the local field is
\(\Q_2(\sqrt2,\sqrt3)\) of degree four. The three quadratic
subfields have discriminant exponents \(3,2,3\), respectively
for \(2,3,6\), by their quadratic discriminants. They are
all ramified, so inertia has dimension two. By the
conductor-discriminant formula \cite{neuk} the local
discriminant exponent is eight, hence the global one is
\(4\cdot8=32\). At three the radical of two gives the
unramified quadratic and the radical of three gives a tame
ramified quadratic. The global discriminant exponent is
\(16(1-1/2)=8\). This proves the discriminant formula.

All four generators are positive. The sum of the finite
inertia dimensions is \(R_x+3\) and the inertia groups span,
by the private primes. The unit \(-1\) maps nontrivially at
three since its residue is a nonsquare and norms of units
from the ramified quadratic have square residue.
Proposition~\ref{exacteight} and the trivial class group give
the asserted elementary abelian group.

The point
\[
 \left(u/v,\sqrt{uv(u-v)(u+v)}/v^2\right)
\]
lies on \(A\), and the nontrivial automorphism of the quadratic
field takes it to its negative. It is nontorsion except in
finitely many directions. Indeed torsion has canonical height
zero and these points have degree at most two, so the height
comparison and Northcott's theorem give finiteness.
Primitivity and positivity give one pair per direction.
A nontorsion anti-invariant point is independent of the rational
subspace after tensoring with \(\Q\), proving the rank gain.
The relative error before specializing the range in the proof
of Theorem~\ref{marks16} is \(O_\epsilon(B^{-1/4+\epsilon})\)
for the empty tuple. Substitute \(B=(X/2^{24})^{1/32}\).
For the marked assertion choose
\(0<\eta<\min(1/4,32\tau)\). Removing finitely many fields
changes any individual tuple count by \(O(1)\), absorbed by
the error using the lower bound on the positive weights.
\end{proof}

\subsection{Large power divisors and multiplicities}
Lemma~\ref{five18} counts directions even without an upper
bound on their height. The same feature persists for some
nonseparable forms. The degree of the reduced divisor and the
multiplicities now play different roles.

\begin{proposition}[Power divisors of normalized values]\label{power19}
Let \(Q\) be a nonconstant integral binary form over \(K\)
of degree \(s\). Over a fixed splitting field write
\(Q=c\prod_{j=1}^{f}\ell_j^{e_j}\), with distinct projective
roots, \(c\ne0\) and \(e_j\ge1\). Fix an integer \(k\ge2\).
Suppose some prime power \(k_0>1\) dividing \(k\) satisfies
\[
      d_j=k_0/\gcd(k_0,e_j),\qquad
      \sum_{j=1}^f(1-1/d_j)>2 .
\]
For \(u=[x_1:x_2]\in\mathbf P^1(K)\) off the roots, take
integral coordinates \(x\) of content \(\mathfrak b\) and put
\[
     \mathfrak a(u)=(Q(x))\mathfrak b^{-s},\qquad
     \mathfrak r(u)=
        \prod_{\mathfrak p:\,k_0\nmid v_{\mathfrak p}(\mathfrak a(u))}
              \mathfrak p .
\]
For some \(C>0\) depending only on the fixed data and \(R\ge1\),
\[
    \#\{u:\N\mathfrak r(u)\le R\}
          \ll R(1+\log R)^C.
\]
In particular if \(\N\mathfrak a(u)\le H\) and
\(\mathfrak d^k\mid\mathfrak a(u)\) for some integral ideal
\(\mathfrak d\) with \(\N\mathfrak d>Z\ge1\), the same bound
applies with \(R=H/Z^k\). The count is zero if \(H/Z^k\le1\).
\end{proposition}
\begin{proof}
The normalized ideal is integral and invariant under changing
coordinates by a common scalar. Fix the squarefree ideal
\(\mathfrak r(u)=\mathfrak r\). Over the splitting field
exclude the primes above \(\mathfrak r\) and a fixed finite
set so that the linear factors have integral primitive
coefficients with pairwise distinct reductions, and the scalar
is a unit. Locally divide the coordinates by a generator of
the extended content. At most one factor can vanish in
reduction. If its order on this primitive pair is \(v\), the
valuation of the extended normalized ideal is \(e_jv\).
It is divisible by \(k_0\), as extension multiplies the base
valuation by a ramification index. Thus \(d_j\mid v\).
The intersection order with the corresponding root is precisely
\(v\), since the two coefficients of the linear form in reverse
order with one sign changed give primitive coordinates for the
root. The other intersection orders are zero.

Discard roots with \(d_j=1\). The remaining orders are powers
of a common prime. The fixed marks lemma of \cite[Lemma~6.4]{iib}
applies over the splitting field by the displayed strict
inequality and bounds the number of directions by
\(C_{\rm dir}^{1+\omega(\mathfrak r)}\), since the number of excluded
primes there is \(O(1+\omega(\mathfrak r))\). This invocation
uses only the fixed marks assertion, independent of the
counting arguments for twists.

Take an integer \(h\ge\max\{2,C_{\rm dir}\}\). For squarefree
\(\mathfrak r\), the number \(h^{\omega(\mathfrak r)}\)
counts its ordered factorizations into \(h\) integral ideals
allowing unit factors. Sum over all products of norm at most
\(R\), dropping squarefreeness. Counting the final ideal and
using partial summation of the ideal count gives the bound
\[
       \sum_{\N(\mathfrak e_1\cdots\mathfrak e_h)\le R}1
        \ll_{K,h} R
        \left(\sum_{\N\mathfrak e\le R}
                      \frac{1}{\N\mathfrak e}\right)^{h-1}
        \ll_{K,h} R(1+\log R)^{h-1}.
\]
Finally \(\mathfrak r(u)\mid\mathfrak a(u)\mathfrak d^{-k}\)
because subtracting multiples of \(k\) preserves every
valuation modulo \(k_0\). This proves the last assertion.
\end{proof}

For a separable form the hypothesis is
\((s-2)(k_0-1)>2\). For quintics with \(k=2\) this gives
a logarithmic loss in place of \(A^\epsilon\) in
Lemma~\ref{five18}, and permits any square ideal divisor.
For a form of degree six with three distinct simple roots and
one triple root, \(k=4\) works since all four orders are four,
whereas \(k=2\) gives equality in the threshold. This result
alone does not yield the large-prime square estimate needed
for a general sextic in the marked count.

\section{Joint small-prime labels}\label{allmarksproof20}

\begin{proof}[Proof of Theorem~\ref{allmarks20}]
We first explain the finite sieve that we use. It is the
block argument of \cite[Lemma~7.12]{iib}, with mutually
exclusive labels at each prime. Let \(M\) be a positive
measure on the label vectors and \(R\) a product probability
with total nonzero probability \(O(1/\N v)\) at \(v\).
For a subset \(J\) of the primes let \(D_J=\prod_{v\in J}\N v\)
and \(M_J\) be the vector of masses with specified nonzero
labels throughout \(J\) and no other restrictions. Define
\(R_J\) likewise. Suppose that
\[
   \|M_J-R_J\|_1\ll B^{-A}D_J^2
            \qquad(D_J\le B^\tau)
\]
for fixed \(A>4\tau>0\), including \(J=\varnothing\).
Then
\begin{equation}\label{labeltv20}
  \|M-R\|_1\ll B^{-A+4\tau}+\exp(-c_0u\log(2+u)).
\end{equation}
Here the norm sums absolute masses.

For bounded \(u\) this follows from the total masses. For
large \(u\) split the primes into blocks of norm in
\((y^{2^{-j-1}},y^{2^{-j}}]\) for \(j\ge0\), omitting empty
blocks. In block \(j\) write \(V\) for the set of primes
with their nonzero labels, and \(\delta_U\) for unit mass at
the configuration supported on \(U\subseteq V\) with the
inherited labels. Expand
\[
 \delta_V=\sum_{J'\subseteq V}
    \sum_{U\subseteq J'}(-1)^{|J'|-|U|}\delta_U
\]
by inclusion--exclusion. Keep \(|J'|<k_j=\lfloor\tau u/4\rfloor+j\).
The error in norm is at most
\(r_j=(1+3^{k_j})\binom{|V|}{k_j}\).
Indeed it vanishes below \(k_j\), and otherwise the kept part
costs at most
\(\binom{|V|}{k_j}\sum_{i<k_j}\binom{k_j}i2^i\).
The tensor product of kept parts therefore has error at most
\(r_*=\prod_j(1+r_j)-1\), by expanding about the exact masses.
The sum of the nonzero probabilities in each block is bounded
by a fixed \(C\) by the prime ideal Mertens estimate.
Under \(R\) the expectation of \(r_j\) is at most
\((1+3^{k_j})C^{k_j}/k_j!\) by independence. Summing these
factorial bounds and using independence across blocks gives
\(\int r_*\,dR\ll\exp(-c_0u\log(2+u))\).

Both the kept tensor and \(r_*\) expand in tests of the
specified nonzero labels on sets \(J\) using at most \(k_j\)
primes per block. For each labeling the coefficient has
norm at most \(4^{|J|}\le D_J\), since the primes of norm
at most \(r+1\) were excluded. Moreover
\(D_J\le y^{\sum_j k_j2^{-j}}\le B^\tau\) for large \(u\).
Transferring either expansion between \(M\) and \(R\)
therefore costs at most
\(O(B^{-A}\sum_{D_J\le B^\tau}D_J^3)=O(B^{-A+4\tau})\)
using the linear bound on the number of ideals. The sum over
labelings is already included in the hypothesis. Transfer the
nonnegative bound \(r_*\) and then the kept tensor. The triangle
inequality proves \eqref{labeltv20}.

\smallskip\noindent\emph{Factors of degree at most five.}
Give each accepted pair realizing the tuple mass
\((\Delta_F B^{2d}w(\mathbf v))^{-1}\) to define \(M\).
Take \(R=\mathcal R_y\). For a test on \(J\), add the prescribed
primes to the tuple without any new ordering constraints.
Lemma~\ref{local16} only uses distinctness and the product bound
\(P D_J\le B^{d/2}\), valid for \(\tau<\eta\). Its main term
gives \(R_J\) after division. For each labeling the absolute
error after division is
\[
 \ll_\epsilon B^\epsilon
       \left(P B^{-d\lambda_F}+B^{-1}P^{1/d}\right)
 \ll_\epsilon B^{-2\nu+\epsilon},
\]
using the lower bound for the original weight, the negative
exponent \(-1+1/d\le0\) on \(D_J\) and \(b_r\le1/2\).
The number of labelings is \(m^{|J|}\ll D_J\), as all but
finitely many primes have norm at least \(m\).
Take \(A=3\nu/2\) and \(\tau=\nu/16\).
Equation~\eqref{labeltv20} gives the required bound.
The collision estimate in Theorem~\ref{marks16} bounds the
normalized number of excess pairs by \(O(B^{-\nu})\).
Discarding them and normalizing the remaining masses costs
\(O(B^{-\nu})\) in norm by the individual field count.

\smallskip\noindent\emph{Rational sextic factors.}
Put \(L_0=(\log B)^{3/4}\). Every prescribed prime is below
\(L_0\) for large \(B\). First impose squarefreeness outside
\(S\) only up to \(L_0\), and impose the tuple. Give every
such trial pair mass
\[
  (\Delta_{F,L_0} B^2 w(\mathbf v))^{-1},
\]
where \(\Delta_{F,L_0}\) truncates the Euler product for
\(\Delta_F\) at \(L_0\). At a larger good prime record the
label \(i\) only for a primitive residue with order one in
\(G_i\), giving label zero in all other cases. This convention
agrees with the desired labels on accepted pairs.

For this trial measure let \(R\) use the original probabilities
up to \(L_0\) and the unconditional probabilities
\(\delta(c_v,q)w_i(c_v,q)\) for \(q>L_0\). The tests on \(J\)
are residue conditions modulo
\[
   Q=(\N\mathfrak m)
       \prod_{\ell\le L_0,\ \ell\notin S}\ell^2
       \prod_{v\in J,\ \N v>L_0}(\N v)^2
     \le B^{o(1)}D_J^2 .
\]
For \(\tau=1/32\) we have \(Q<B\). Each residue class in
\(B\Omega\) has count \(B^2\operatorname{vol}(\Omega)/Q^2+
O(B/Q+1)\) by the boundary estimate of Lemma~\ref{local16}.
The classes for different nonzero labelings are disjoint,
so the sum of errors is \(O(BQ)\). The Chinese remainder
theorem and the local fractions in that lemma give precisely
\(R_J\) after division. Since
\(1/w(\mathbf v)\ll_\epsilon P^{1+\epsilon}=B^{o(1)}\),
we may use \(A=1/2\) in \eqref{labeltv20}. The product law
differs from \(\mathcal R_y\) by \(O(1/L_0)\) in norm by
telescoping, since \(1-\delta(c_v,q)=O(q^{-2})\).
Also \(\Delta_{F,L_0}/\Delta_F=1+O(1/L_0)\).

Now discard the trial pairs failing squarefreeness. By
Lemma~\ref{tail9} with its exponent \(\kappa\), at most
\(O(B^2(\log B)^{-\kappa})\) such pairs occur in the entire
box. We charge this loss once before examining any event on
the labels. The missing-block condition costs \(O(1)\) as in
Lemma~\ref{local16}. The collision proof in
Theorem~\ref{marks16} only uses separability and total degree
after squarefreeness has been imposed. Hence it costs
\(O_\epsilon(B^{1+\theta_r+\epsilon})\) excess pairs,
where \(\theta_r=3/(2\sqrt r)<1\). After division all losses
together are
\[
 \ll_\epsilon (\log B)^{-\kappa+\alpha(1+\epsilon)}
           \ll \epsilon_B
\]
for sufficiently small fixed \(\epsilon>0\).
The trial mass is \(1+O(B^{-1/2})\) by the empty test.
This proves the individual field count, and normalization
gives the claimed variation estimate. An impossible label
has no reduced root and gives exact zero. Summing the individual
counts uses exactly the positive weighted comparison at the
end of the proof of Theorem~\ref{marks16}, which requires no
factor-degree bound. This proves the incidence assertion.
\end{proof}

\begin{corollary}[Exact small-prime counts by type]\label{rarecounts20}
Set \(l=\log\log B\), \(y=B^{1/l}\). Index the types by
\(j=(i,c)\) with \(h_i(c)>0\), where \(c\) ranges over
conjugacy classes in \(\Gal(E/K)\). Put
\[
 a_j=\frac{h_i(c)|c|}{[E:K]},\qquad
 p_{vj}={\bf1}_{c_v=c}w_i(c_v,\N v),\qquad
 \mu_j=\sum_v p_{vj}.
\]
All sums and products over \(v\) here use the primes observed
by \(\mathcal L_y\), excluding the prescribed tuple. Let \(N_j\)
count labels \(i\) at primes of class \(c\). Define
\[
 H_B(z)=\prod_v (1+s_v(z))e^{-s_v(z)},\qquad
 s_v(z)=\sum_j p_{vj}(z_j-1).
\]
For nonnegative integers \(n_j\le C l\) with fixed \(C\), put
\(x_j=n_j/l\) and
\[
 I(x)=\sum_j \big(a_j-x_j+x_j\log(x_j/a_j)\big)
\]
with zero logarithmic term at zero. In the sextic case require
\(I(x)\le\kappa-\alpha-\xi\) for fixed \(\xi>0\).
In the other case no such restriction is needed. Uniformly,
\[
 \Pr_{\mathcal L_y}(N_j=n_j\text{ for all }j)=
 \left(H_B((n_j/\mu_j)_j)+O(1/l)\right)
              \prod_j e^{-\mu_j}\frac{\mu_j^{n_j}}{n_j!}.
\]
The displayed correction is bounded above and away from zero.
\end{corollary}
\begin{proof}
Since \(w_i(c,q)=h_i(c)/q+O(q^{-2})\), the Chebotarev
Mertens estimate \cite{mert} gives
\(\mu_j=a_j l+O(\log l)\). Indeed \(\log\log y=l-\log l\),
and removed primes of norm at most \((\log B)^2\) contribute
\(O(\log l)\) by Mertens, while the tuple contains \(O(\log B)\)
primes in all. Thus all ratios \(n_j/\mu_j\) are bounded.
On each fixed complex polydisc \(H_B\) is uniformly bounded,
since each local factor differs from one by \(O((\N v)^{-2})\)
there. On a fixed nonnegative real box it is also bounded
away from zero. At each of the finitely many small primes
the probability of no label is positive since a primitive
nonroot exists. The other factors are controlled by the
convergent sum of the same errors.

Under the product law the generating polynomial equals
\(H_B(z)\exp(\sum_j\mu_j(z_j-1))\).
Write \(H_B(z)=\sum_b h_b z^b\) with nonnegative multi-indices
\(b\), allowing signed coefficients. After extracting the
coefficient at \(n\) and dividing by the Poisson masses the
answer is
\[
        \sum_b h_b \prod_j (n_j)_{b_j}\mu_j^{-b_j},
\]
where \((n)_k\) is the falling factorial, zero for \(k>n\).
For \(k\ge2\) the difference \(n^k-(n)_k\) lies between
zero and \(\binom{k}{2}n^{k-1}\) by counting repeated indices.
Thus replacing the factorials by ordinary powers costs
\(O(1/l)\). Explicitly the error per product is
\(O((1+\sum b_j)^2 D^{\sum b_j}/l)\) with \(D\ge1\) bounding
all the ratios. Cauchy's estimate on the polydisc of radius
\(2D\) makes the sum of these errors against \(|h_b|\)
converge with the stated bound. This proves the product-law
formula, including zero counts.

By Stirling's estimate the product of Poisson masses is
\(\exp(-l I(x)+O(\log l))\) uniformly. Here \(u=l\), so
the exponential error of Theorem~\ref{allmarks20} divided by
this product is \(o(1/l)\), as is the power error in the
first case. In the sextic case use the sharper bound
\(O_\epsilon((\log B)^{-\kappa+\alpha(1+\epsilon)})\)
before weakening the exponent in that proof, taking
\(\alpha\epsilon<\xi/2\). This too costs \(o(1/l)\) after
division.
\end{proof}

For example an irreducible rational sextic has
\(\sum_j a_j=1\) by the transitive action on its roots and
the orbit-counting formula. With the tuple empty, choose
\(\alpha=1/10\) and \(n_j=\lfloor a_j l/2\rfloor\).
Then \(I(x)\to(1-\log 2)/2<\kappa-\alpha\). The corollary
thus applies when every accessible type has about half its
usual number of small ramified primes.

\section{Scope and open questions}
The elementary-divisor formula applies beyond the form construction, but the limiting detection argument needs enough sampled primes in every relevant conjugacy class. The theorem does not assert that all fields of the same degree have the displayed law. For families generated by actual values of the forms, a growing number of blocks, arbitrarily large irreducible factors, and the extension of the descent construction beyond separable norm forms are separate problems. The correction concerns the ordinary genus quotient, not the full ideal class group. In particular the explicit group in Example~\ref{ex8} gives no upper bound on the rank of the full class group.

\smallskip\noindent\emph{Open questions.}
Can the cube approximation of Corollary~\ref{cube19} be made
quantitative as \(t\) grows? One precise version asks for
convergence of the first fixed number of ratio coordinates
to the corresponding marginal of the measure proportional
to \(D(\mathbf a,u)^{-n/L}\,du\), with
\(\mathbf a=(n_i/L)_i\), when \(n=O(L)\), \(t\to\infty\)
and the arrangement varies with fixed \(K,p,E\). For instance,
take \(t=o(\sqrt L)\), possible arrays and only the exclusions
required in the definition of the intrinsic family. One would need
to control the effect of the excluded small primes as well
as the relative error in a shrinking order chamber.
The mixed counts for growing arrangements retain the exact
order restriction but provide no such approximation.

For simultaneous form values, can one remove the small-prime
cutoff in Corollary~\ref{rarecounts20} and retain a relative
asymptotic for the full counts of Frobenius types? Theorem~\ref{allmarks20}
allows rational sextic factors for individual marks of logarithmically
bounded product. Can that product grow as a fixed positive power
of \(B\) in the sextic case? The absolute square-divisor estimate
of Lemma~\ref{tail9} need not be small compared with the expected
count for such a tuple.

\section{Code and reproducibility}
The code, reference outputs and reproducibility instructions for this article are available on Zenodo at \href{https://doi.org/10.5281/zenodo.25880887}{\texttt{10.5281/zenodo.25880887}}.

The earlier suite is included as \texttt{R18\_Reproducibilidad.zip}.
From the extracted archive run \texttt{python verify\_all.py}
to compare the CPU checks with the reference outputs.
All paths to individual programs are relative to \texttt{checks/}
unless prefixed by that directory.

Use Python 3.12 with assertions enabled. From the \texttt{checks}
directory run the CPU scripts below with the Python interpreter.
Each has reference output with the same stem and extension
\texttt{.txt}. The files for independent CPU reproduction need
no GPU software. The historical GPU comparisons describe the
separate generation of the prime lists.

The program \texttt{genus18.py} checks 3,594 rescaled pairs, including 72 square-divisibility cases. Compare the output with \texttt{genus18.txt}.

The GPU implementation uses PrimeLabCUDA 2.0.0 with the wheel backend for prime generation on an NVIDIA RTX 3050 Laptop GPU. Classification and integer sums then run on the host. The program \texttt{prime\_types\_cpu.py} uses an independent sieve, checking the residue classes by Euler's criterion. Both computations hash the ordered stream of rational primes above seven by encoding each in four little-endian bytes. Both round each local probability down on the grid \(10^{-16}\) before summing with prime-ideal multiplicities. Adding one grid unit per prime ideal bounds the total rounding error. The output intervals also account for rounding to eight decimal places. These tests do not enumerate global fields or prove the limiting assertions.

\subsection*{Scope of the supplementary checks}
The accompanying directory \texttt{Checks26} includes Lean~4.36.0 source files for selected steps. In \texttt{PowerLayers.lean}, \texttt{imageLayer} proves the image-intersection step in Proposition~\ref{exacteight} for every iterate. In that statement \(f=\pi\), the two endomorphisms are multiplication by \(p\), and the iteration index is \(j-1\). The file \texttt{finite\_layers.py} checks the predicted image orders in explicit presentations. The arithmetic identification of the extension uses class field theory as in the proof.

\section*{Provenance}

ChatGPT and Codex assisted with research, mathematical arguments, writing and computational checks.

\end{document}